\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype,needspace,longtable}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks,	linkcolor={red!50!black},	citecolor={blue!50!black},	urlcolor={blue!80!black},
pdftitle={Zamolodchikov Integrability, Scattering and Laurent Positivity in Affine-Finite T-Systems},pdfauthor={JiaRui Fei},pdflang={en-US}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\cC}{\mathcal C}
\newcommand{\cU}{\mathcal U}
\newcommand{\cW}{\mathcal W}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\aff}{\widetilde}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em#1}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\init}{in}

\allowdisplaybreaks[2]
\title[Integrability, scattering and Laurent positivity]
{Zamolodchikov Integrability, Scattering\\ and Laurent Positivity in Affine--Finite $T$-Systems}
\author{JiaRui Fei}
\address[JiaRui Fei]{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\date{}

\begin{document}
\begin{abstract}
We prove Zamolodchikov integrability for symmetrizable affine--finite $T$-systems, including all nineteen ADE families and the twisted affine types. Every element of the upper cluster
algebra satisfies a linear recurrence under alternating mutations. We construct a generically finite cover on which the dynamics is monomial. The Galois group of the cover is a finite Weyl group
whose longest element determines tropical scattering.

We identify Weyl orbit sums of characters on the cover with cluster theta functions. They form an integral basis of a polynomial algebra of conserved quantities characterized by periodic tropical
solutions. It contains the coefficients of the minimal recurrence at every step. For a universally positive element, write the minimal polynomial at a given step as $\sum_{k=0}^m(-1)^k J_k X^{m-k}$. This step gives minimum order if and only if the Toeplitz matrix of the $J_k$ is totally nonnegative at some positive initial point. In that case every minor has nonnegative integral Laurent coefficients in every cluster. For $\aff D_4$ times a path, the normalized recurrence of shortest time span can have $J_3<0$ at every positive initial point.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

The Kronecker quiver gives a first example of how a nonlinear
recurrence can imply a linear one. If $x_{j-1}x_{j+1}=x_j^2+1$,
then
\[ \frac{x_{j-1}^2+x_j^2+1}{x_{j-1}x_j}=\frac{x_{j-1}+x_{j+1}}{x_j}=\frac{x_j^2+x_{j+1}^2+1}{x_jx_{j+1}}. \]
The common value $H$ is independent of $j$. We obtain
$x_{j+1}+x_{j-1}=Hx_j$ and hence $x_{j+2}+x_{j-2}=(H^2-2)x_j$.
The even and odd subsequences are the sequences at the two
vertices of the quiver. More generally, \emph{Zamolodchikov
integrability} asks whether the sequence at each vertex satisfies
a linear recurrence with coefficients independent of time under
alternating mutations.

The affine case goes back to the friezes of Assem, Reutenauer
and Smith \cite{ARS}. Keller and Scherotzke used categorification
and folding to prove linear recurrences for affine quivers
\cite[Theorems~2.1 and~9.1]{KS}. Pylyavskyy formulated the problem
for \emph{recurrent quivers}, where mutation at either color reverses
every arrow, and treated products of an even cycle and a path
\cite[Theorem~1.12]{Py}. Galashin and Pylyavskyy classified the
affine--finite ADE bigraphs and conjectured integrability and a
tropical scattering law for all nineteen families \cite{GP}.
We prove both conjectures for symmetrizable pairs, treating types
$B,C,F_4,G_2$ together with $A,D,E$. Their positivity questions
depend on how we compare recurrences at different steps.

\medskip
\noindent\textbf{The $T$-system.}
Let $A,B$ be commuting nonnegative integer matrices on a finite
set $V$ such that $2I-A,2I-B$ are symmetrizable generalized Cartan
matrices. Join $u,v$ by a red edge if $A_{uv}>0$ and a blue edge
if $B_{uv}>0$. We require the edge sets to be disjoint and their
union to be connected and bipartite with colors $\epsilon_v\in\{0,1\}$.

We call $(A,B)$ an \emph{affine--finite pair} if $2I-A$ has
affine type on each red component and $2I-B$ has finite type on
each blue component. Thus after symmetrization the form is positive
semidefinite of corank one on each red component and positive
definite on each blue component \cite[Chapter~4]{Kac}. The red
components, called \emph{affine slices}, may be untwisted or
twisted. An isolated blue vertex has type $A_1$.

Symmetric pairs give precisely the affine--finite ADE bigraphs of
Galashin and Pylyavskyy \cite[Definition~1.1.7]{GP}, counting the
double edge of $\aff A_1$ twice. Chin \cite[\S2]{Chin} studies the
analogous pairs with both matrices of finite type.

Fix an affine--finite pair. The \emph{$T$-system} with independent initial
variables $x=(x_v)_{v\in V}$ is given by $T_v(\epsilon_v)=x_v$ and
\begin{equation*}\tag{T}\label{eq:system}
 T_v(j-1)T_v(j+1)=
 \prod_{u\in V} T_u(j)^{A_{vu}}+\prod_{u\in V} T_u(j)^{B_{vu}}
 \qquad(j\not\equiv\epsilon_v\bmod 2).
\end{equation*}
We omit factors with exponent zero. We use a common time shift at
all vertices, with $T_v(j)$ defined for $j\equiv\epsilon_v\bmod2$.
In restricted $T$-systems of quantum affine algebras the shifts can
depend on root length \cite[Definition~1.1]{IIKKN}.

Let $K=\Q(x_v:v\in V)$ and $F(x)_v=T_v(\epsilon_v+2)$.
This birational map acts on $K$ by $F^*f=f\circ F$. The $T_v(j)$
are cluster variables for the coefficient-free exchange matrix
$\mathsf P=\Sigma(A-B)^\tr$ with $\Sigma=\diag((-1)^{\epsilon_v})$
(Section~\ref{sec:growth}). The \emph{upper cluster algebra}
$\cU$ is the intersection of the rings $\Z[(x'_v)^{\pm1}:v\in V]$
over all clusters $x'$ \cite[Definition~1.6]{BFZ}.

For $0\ne f\in K$ define $a_f(n)=(F^n)^*f$ and let $U$ be the
shift $(Ua)(n)=a(n+1)$. For $f=x_v$ we write
$a_v(n)=T_v(\epsilon_v+2n)$. A \emph{recurrence at step $d$},
where $d$ is a positive integer, is a relation
\[ P(U^d)a_f=0,\qquad P(X)=\sum_{k=0}^m(-1)^kJ_kX^{m-k}\in K[X],\qquad J_0=1,\quad J_m\ne0. \]
The coefficients must work for every $n\in\Z$. The \emph{order}
is $m$ and the \emph{time span} is $2dm$. The recurrence is
\emph{normalized} if $J_m=1$, as in \cite[Conjecture~3.6.1]{GP}.
We call $f$ \emph{conserved} if $F^*f=f$.

We write $P_{f,d}$ for the \emph{minimal polynomial} at step $d$,
the monic polynomial of least degree annihilating $a_f$ in $U^d$,
when it exists. We first characterize the rational functions
whose iterates satisfy a recurrence. Regularity here refers to the
functions $a_f(n)$ in the initial variables after cancellation.

\Needspace{8\baselineskip}
\begin{maintheorem}\label{thm:integrability}
For $0\ne f\in K$, the sequence $a_f$ satisfies a linear recurrence
if and only if the functions $a_f(n)$ for $n\ge0$ are regular on
a common nonempty Zariski open subset of the initial torus.

There is a common step $q$ at which every nonzero $f\in\cU$ satisfies
a normalized recurrence with conserved coefficients in $\cU$.
For such $f$ and every $d\ge1$, $P_{f,d}$ has conserved coefficients
in $\cU$ and constant term $\pm1$. The normalized recurrence of least order
at step $d$ is unique. Its polynomial $Q_{f,d}$ equals $P_{f,d}$
if $P_{f,d}$ is normalized and $(X+1)P_{f,d}$ otherwise.
\end{maintheorem}

For $f=x_v$ we write $P_{v,d}$ and $Q_{v,d}$. For ADE bigraphs this
case proves Conjectures~3.6.1 and~3.6.2 of \cite{GP}, with $i=2d$
and $N+1=m$. We use the numbering of the arXiv versions cited.

\medskip
\noindent\textbf{Scattering.}
The \emph{tropical $T$-system} starts from arbitrary real initial
values. Write $u_j$ for the vector of values at time $j$, extended
by zero on vertices of the other color. On the vertices of color
opposite to $j\bmod 2$ the rule is
\begin{equation*}\tag{\(\mathrm{T}_{\mathrm{trop}}\)}\label{eq:tropical}
 u_{j-1}+u_{j+1}=\max(Au_j,Bu_j),
\end{equation*}
where we take the maximum coordinatewise. We say the slices
\emph{separate} on an interval if the red term attains the maximum
at every update there. Each slice then evolves independently by
a linear recurrence.

Index the slices by $1,\ldots,r$. On slice $i$ write $\delta_i$
and $\delta_i^\vee$ for the primitive positive integral right and
left null vectors of $2I-A$ on that slice, extended by zero elsewhere.
Thus $A\delta_i=2\delta_i$ and $A^\tr\delta_i^\vee=2\delta_i^\vee$.
On an interval of separation the \emph{signed speed}
$\langle\delta_i^\vee,u_{j+1}-u_j\rangle$ is constant. The right
null vector gives the relative growth rates of the vertices on
the slice. The left one measures its speed. For ADE bigraphs
these vectors coincide, as in \cite{GP}.

A \emph{tensor product} $\widehat\Lambda\otimes\Lambda$ has
$A=A_{\widehat\Lambda}\otimes I$ and $B=I\otimes A_\Lambda$
after a common relabeling. Here $A_\Gamma$ denotes twice the
identity minus the Cartan matrix of a diagram $\Gamma$.
The slices are copies of $\widehat\Lambda$ indexed by the vertices
of the finite diagram $\Lambda$.
In such a product let $\eta$ act on the second factor by the
\emph{opposition involution}, the diagram automorphism induced by the
negative of the longest Weyl group element. In every other case set
$\eta=1$. We use $\eta$ both on slices and on vertices.

\begin{maintheorem}\label{thm:scattering}
For every real initial assignment the slices separate for all
sufficiently large $|j|$. The total number of pairs $(v,j)$ with
$(Bu_j)_v>(Au_j)_v$ is bounded in terms of $(A,B)$ alone. If
$s_i^-$ and $s_i^+$ denote the absolute speeds for $j\ll0$ and
$j\gg0$, respectively, then $s_i^+=s_{\eta(i)}^-$.
\end{maintheorem}

Galashin and Pylyavskyy deduced separation for integral data
from integrability and proved the speed formula for the product
of an even cycle and a path \cite[Proposition~4.2.1 and
Theorem~4.3.1]{GP}. Theorem~\ref{thm:scattering} proves Conjectures~4.4.1--4.4.3 of
\cite{GP}. Only products with finite factor $A_r$ ($r\ge2$),
$D_r$ ($r$ odd) or $E_6$ can permute the speeds nontrivially.

\medskip
\noindent\textbf{Order and time span.}
The greatest common divisor argument in \cite[\S3.6]{GP}
compares characteristic polynomials in a common shift.
In particular, any recurrence $P(U^d)a_v=0$ satisfies
\begin{equation*}\tag{*}\label{eq:span}
 P_{v,1}(X)\mid P(X^d),\qquad \deg P_{v,1}\le d\deg P.
\end{equation*}
The degree on the right measures half the time span. For a cycle
times a path, Galashin and Pylyavskyy measure length by elapsed
time in the proof of \cite[Corollary~3.4.2]{GP} and count terms
at a fixed spacing in \cite[Corollary~3.4.4]{GP}. Section~3.6 of
\cite{GP} leaves open how to choose the spacing when minimizing
the order and minimizing the time span give different answers.

At the center of an end slice of $\aff D_4\otimes A_3$ the unique
normalized recurrence of shortest span has step one and order
sixteen. Its $J_3$ is negative at every positive initial point
$x\in\R_{>0}^V$. At step two the order falls to ten and the time
span increases from $32$ to $40$. Thus Conjectures~3.6.3--3.6.5
of \cite{GP} fail under the shortest-span interpretation.
Corollary~\ref{cor:counter} gives the same obstruction for
$\aff D_4$ times any path with at least two vertices. All three
conjectures hold when we minimize the order over all positive steps.

We minimize over $K$. Specialization can lower the order
(Corollary~\ref{cor:numerical}). We call $0\ne f\in\cU$
\emph{universally positive} if its Laurent coefficients in every
cluster are nonnegative. This includes all cluster variables.
We take $q$ as in Section~\ref{sec:growth}.

\Needspace{11\baselineskip}
\begin{maintheorem}\label{thm:spectrum}
For every nonzero $f\in\cU$ there is a positive divisor $d_f$ of
$q$ with the following property. At any positive initial point,
all roots of $P_{f,d}$ are positive real numbers if and only if
$d_f\mid d$. At these steps $P_{f,d}=Q_{f,d}$ and the order is
minimal among all steps.

If $f$ is universally positive, the multiples of $d_f$ are exactly
the steps of minimum order, for both $P_{f,d}$ and $Q_{f,d}$.

For every vertex $v$ and every $d\ge1$ we have
\[ P_{\eta(v),d}(X)=\frac{X^{\deg P_{v,d}}P_{v,d}(X^{-1})}{P_{v,d}(0)}. \]
The lists of coefficients $J_k$ for $Q_{\eta(v),d}$ and $Q_{v,d}$
are reverses of one another.
\end{maintheorem}

Write $d_v=d_{x_v}$. Example~\ref{ex:sign} shows why the assumption of
universal positivity matters. The vertex case proves
Conjecture~3.6.5 of \cite{GP} for minimum order. We interpret Conjectures~3.6.6 and~3.6.7 as
reversal of the lists $(J_0,\ldots,J_m)$, as in
\cite[Corollary~3.4.5]{GP}. For $\eta(v)=v$ this list is
palindromic. With alternating signs the polynomial is reciprocal
in even degree and anti-reciprocal in odd degree.

\medskip
\noindent\textbf{Laurent positivity.}
For a recurrence of order $m$ we extend its coefficient list
by $J_k=0$ outside $0\le k\le m$ and form the \emph{Toeplitz matrix}
$\mathcal J=(J_{j-i})_{i,j\in\Z}$. In the notation of \cite[\S3.6]{GP},
we take the upper limit in the definition of $\mathcal J$ to be
$N+1$, the degree of the recurrence. A real matrix is \emph{totally
nonnegative} if all its finite minors are nonnegative.

\begin{maintheorem}\label{thm:laurent}
There are $r$ algebraically independent conserved functions
$H_1,\ldots,H_r\in\cU$ such that for every nonzero $f\in\cU$ and
every $d\ge1$ the coefficients of $P_{f,d}$ and $Q_{f,d}$ belong
to $\Z[H_1,\ldots,H_r]$.

If $d_f\mid d$, all $J_0,\ldots,J_m$ of $P_{f,d}=Q_{f,d}$ are
universally positive. For integers $i_1<\cdots<i_s$ and
$j_1<\cdots<j_s$, the minor $\det(J_{j_b-i_a})_{a,b=1}^s$ is
universally positive if $0\le j_a-i_a\le m$ for every $a$, and
vanishes otherwise.

If $d_f\nmid d$, fix any positive initial point. Every recurrence
for $a_f$ at step $d$ with coefficients regular there has a
negative Toeplitz minor at that point.
\end{maintheorem}

This proves Conjectures~3.6.3 and~3.6.4 of \cite{GP} for minimum
order, strengthening the assertion on minors from the initial
cluster to every cluster. For an even cycle times a path, Galashin
and Pylyavskyy express the coefficients in terms of cylindrical
dimer Hamiltonians \cite[Corollary~3.4.2]{GP}. Pylyavskyy proves
coefficientwise total nonnegativity for the sequence of dimer
partition functions indexed by height \cite[Theorem~1.1]{PyDim}.

\medskip
\noindent\textbf{Outline of the proof.}
The red products in \eqref{eq:system} define a monomial map $D$.
We solve $F\pi=\pi D$ by formal series graded by the affine slices.
Linear growth of Laurent exponents forces termination
(Sections~\ref{sec:growth}--\ref{sec:cover}). Vandermonde inversion
extends the finite expansions to $\cU$ (Section~\ref{sec:recurrence}).
We identify the Galois group through its action on tropical speeds
(Section~\ref{sec:scattering}) and compare steps using a unique
positive lift in a distinguished chamber
(Sections~\ref{sec:positive}--\ref{sec:intervals}).

In Section~\ref{sec:theta} we characterize $\Z[H_1,\ldots,H_r]$
by periodic tropical solutions. Convexity along the tropical
evolution reduces Laurent positivity to the signs of the coefficients
in the basis of Weyl orbit sums. Corollary~\ref{cor:theta} identifies
these sums with theta functions. Section~\ref{sec:examples} treats a pair with
two affine types and proves Keller and Scherotzke's conjectural
formulas \cite[\S10]{KS} for $\aff E_6$ (Proposition~\ref{prop:e6}).

\section{Linear growth of the Laurent exponents}\label{sec:growth}

We identify the initial state $(u_0,u_1)$ with $u=u_0+u_1\in\R^V$
and write $\tau$ for the map advancing this state by two time
units under \eqref{eq:tropical}. For a vector $z\in\R^V$,
$(z)_a$ denotes its restriction to color $a\in\{0,1\}$, extended
by zero on the other color. We use column vectors and the Euclidean pairing
and norm.

\subsection{Mutations and weights}
\begin{lemma}\label{lem:common}
The matrices $A,B$ admit a \emph{common symmetrizer}, a positive
integral diagonal matrix $\mathsf H$ such that
$\mathsf H A=A^\tr\mathsf H$ and $\mathsf H B=B^\tr\mathsf H$.
\end{lemma}

\begin{proof}
By connectedness $A+B$ is irreducible. Let $u,v$ be its positive
right and left Perron vectors. Each of $A,B$ commutes with $A+B$
and hence preserves its Perron line. The same argument applies
to the transposes, as in the finite case
\cite[proof of Lemma~3.14]{Chin}. Thus $u,v$ restrict to right and
left Perron vectors on each component of either color.

On each component a symmetrizer sends the restriction of $u$ to
a positive multiple of the restriction of $v$. Hence $\diag(v_j/u_j)$
symmetrizes both matrices. The ratios of its entries along edges
are rational, so connectedness allows us to rescale it to an
integral matrix.
\end{proof}

Both $\mathsf H^{-1}\mathsf P$ and $\mathsf P\mathsf H$ are
skew-symmetric by Lemma~\ref{lem:common} and bipartiteness.
Start with the initial \emph{seed}, consisting of the cluster $x$
and the matrix $\mathsf P=(p_{uv})$. With $[a]_+=\max(a,0)$,
\emph{mutation} at $v$ replaces $x_v$ by
\[ \frac{\prod_u x_u^{[p_{uv}]_+}+\prod_u x_u^{[-p_{uv}]_+}}{x_v} \]
and fixes the other variables. It negates the entries in row and
column $v$ and adds $[p_{iv}]_+[p_{vj}]_+-[-p_{iv}]_+[-p_{vj}]_+$
to every other $p_{ij}$ \cite[Definition~4.2]{FZ}. We obtain all
clusters by iterating this rule with the current matrix.

Mutations at vertices of the same color commute. Mutating all
vertices of color zero adds $(AB-BA)_{ji}=0$ to $p_{ij}$ for $i,j$
of color one. Thus it negates $\mathsf P$. The same holds with the
colors interchanged, as in \cite[Corollary~1.1.6]{GP} and
\cite[proof of Proposition~4.16]{Chin}. The exponents in column $v$
give exactly the two products in \eqref{eq:system}. Thus mutating
first at color zero and then at color one gives $F$. The reverse
order gives $F^{-1}$. Since the two mutations of whole colors
restore the exchange matrix, $F^*$ permutes the clusters and
preserves $\cU$ and its universally positive elements.
By the Laurent phenomenon and positivity
\cite[Theorem~3.1]{FZ}, \cite[Theorem~4.10]{GHKK}, every coordinate
of $F^n$, $n\in\Z$, is a Laurent polynomial with nonnegative integer
coefficients in any cluster.

For a nonzero Laurent polynomial $f=\sum_\alpha f_\alpha x^\alpha$,
its \emph{support} is the set of $\alpha$ with $f_\alpha\ne0$ and
its \emph{weight} at $u$ is $\wt_u f=\max_{f_\alpha\ne0}\langle\alpha,u\rangle$.
The \emph{initial form} $\init_u f$ is the sum of the terms of
maximum weight. Weights add under multiplication and initial
forms multiply. Thus both extend to nonzero rational functions by
taking differences and quotients, respectively.
The \emph{tropicalization} of a rational map sends $u$ to the
vector of weights of its coordinates at $u$. In subtraction-free
expressions addition becomes maximum. Hence
\begin{equation}\label{eq:support}
 (\tau^n u)_v=\wt_u (F^n)_v\qquad (n\in\Z).
\end{equation}
Each coordinate of $\tau^n$ is therefore convex and positively
homogeneous.

\subsection{Evolution on the affine slices}
A monomial map with coefficient one acts on both weights and
logarithms of positive points by its exponent matrix. We use
the same letter for the map and this matrix. In particular, the
\emph{red evolution} $D$ advances the system by two time units
using only the red products in \eqref{eq:system}. On weights it
replaces the maximum in \eqref{eq:tropical} by $Au_j$. Each single
red update is a monomial involution, so $D$ is unimodular.

Let $\iota,\iota^\vee\colon\R^r\to\R^V$ have columns $\delta_i$
and $\delta_i^\vee$, respectively. On each slice there is a
positive integer $\kappa_i$ with $\mathsf H\delta_i=\kappa_i\delta_i^\vee$,
by primitivity. Write
\[ c_i=\tfrac12\langle\delta_i^\vee,\delta_i\rangle,\qquad \mathsf W=\diag(\kappa_i c_i). \]
On either color the restrictions of $\delta_i^\vee,\delta_i$
pair to $c_i$. Indeed, evaluating
$\langle(\delta_i^\vee)_0,A(\delta_i)_1\rangle$ first with the
right and then with the left eigenvector equation gives twice
the respective pairings.

On weights each red update is a simple reflection for $2I-A$.
It preserves $\mathsf H(2I-A)$ and fixes the radical $\iota\R^r$
pointwise. Since the $\delta_i$ are primitive with disjoint supports,
the quotient $\Z^V/\iota\Z^r$ is a lattice. Its form is positive
definite, so $D$ has finite order on it. We take $q$ to be this
order or any positive multiple. For symmetric $A$ one may take the
least common multiple of the affine Coxeter numbers
\cite[Table~3 and Proposition~4.1.4]{GP}.

Writing $S=D^q$, we have
\begin{equation}\label{eq:shear}
 S=I+R,\qquad Ru=\iota\left(
 \frac{2q}{c_i}\langle\delta_i^\vee,u_1-u_0\rangle\right)_{i=1}^r,
 \qquad R^2=0.
\end{equation}
Indeed, $Su-u\in\iota\R^r$ and $\langle\delta_i^\vee,u_j\rangle$
is an arithmetic progression under the red updates. Its change
over $2q$ time units is $2q$ times its first difference. Dividing
by $c_i$ gives the coefficient of $\delta_i$ in $Su-u$.
Thus $\operatorname{im}R=\iota\R^r$ and $\|D^n\|=O(1+|n|)$.

Since $B$ preserves the $2$-eigenspace of $A$, there is a matrix
$b$ such that $B\iota=\iota b$. Primitivity gives nonnegative
integer entries, and connectedness gives irreducibility. For ADE
bigraphs the entries between adjacent slices are the factors in
\cite[Corollary~2.1.5]{GP}. Define
\[ C=2I-b,\qquad \cC=\{h\in\R^r:Ch\ge0\}, \]
with inequalities interpreted coordinatewise. Since
$\iota^\tr\mathsf H\iota=2\mathsf W$, we have
$2\mathsf W C=\iota^\tr\mathsf H(2I-B)\iota$. Thus $\mathsf W C$
is symmetric positive definite, and the Perron eigenvalue of $b$
is less than two. The geometric series for $b/2$ shows that
$C^{-1}$ is entrywise nonnegative. The interior $\cC^\circ$
consists of all $h$ with $Ch>0$.

For $h\in\cC$, the state $\iota h$ is fixed by $\tau$.
Indeed, the red and blue expressions at $v$ on slice $i$ are
$2\delta_i(v)h_i$ and $\delta_i(v)(bh)_i$. The red expression is
strictly larger when $h\in\cC^\circ$.

\subsection{Two opposite initial assignments}

\begin{proposition}\label{prop:linear}
There is a constant $K_1$ such that, for every $n\in\Z$, each
exponent $\alpha$ occurring in any coordinate of $F^n$ in the
initial cluster satisfies $\|\alpha\|\le K_1(1+|n|)$. The maximum
of these norms grows linearly in $|n|$.
\end{proposition}

\begin{proof}
Choose a positive Perron vector $p$ of $b$ with eigenvalue $\rho<2$.
Then $\delta=\iota p$ satisfies $A\delta=2\delta$ and $B\delta=\rho\delta$.
Consider the two assignments with $u_0=0$ and $u_1$ equal to the
restriction of $\delta$ or $-\delta$ to color one. At time $j$ the
values are the restriction of $s_j\delta$ to the appropriate color,
where
\[ s_{j+1}+s_{j-1}=\max(2s_j,\rho s_j),\qquad s_0=0,\quad s_1=\pm1. \]
For $s_1=1$ we have $s_j=j$ for $j\ge0$. For $s_1=-1$ the
successive differences are nondecreasing, since the second
difference is $(2-\rho)[-s_j]_+$. Until the first positive
increment we have $s_j\le-1$ for $j\ge1$, so the differences
increase by at least $2-\rho$ at each step. Eventually $s_j$
becomes positive and then grows with constant positive increment.

Along either trajectory the red term exceeds the blue term by
at least $\kappa(1+j)$ at every update for some $\kappa>0$ and
all large $j$. Perturb the state by at most $\varepsilon$ at a
fixed sufficiently late time and continue by the red recurrence.
By \eqref{eq:shear} the error at time $j$ is $O(\varepsilon(1+j))$.
For small enough $\varepsilon$ the red term still dominates at
every later update. By continuity of the finitely many earlier
updates, we obtain uniform linear bounds on neighborhoods of the
two initial assignments.

The convex hull of these neighborhoods contains a ball about
zero. By convexity, $\tau^n$ is bounded above there coordinatewise
by $O(1+n)$ for $n\ge0$. Evaluating \eqref{eq:support} on the
boundary in the direction of each nonzero exponent gives the
upper bound. The trajectory $s_j=j$ gives the lower bound.
Reversing time by $j\mapsto1-j$ and interchanging the colors
gives the same bounds for negative iterates.
\end{proof}

\section{A rational parametrization}\label{sec:cover}

Let $x$ and $y$ be coordinates on two copies of the algebraic
torus $\Gm^V$. We seek a rational map $x=\pi(y)$ over $\Q$
satisfying $F\pi=\pi D$ and $\init_{\iota h}\pi_v=y_v$ for all
$h\in\cC^\circ$.

\begin{example}\label{ex:kronecker}
For the Kronecker quiver $\aff A_1\otimes A_1$ write $y_0=t$ and
$y_1=zt$. The red map $D$ fixes $z$ and sends $t$ to $z^2t$.
The recurrence $x_{j-1}x_{j+1}=x_j^2+1$ has the solution
\[ x_j=tz^j+\frac{t^{-1}z^{-j}}{(z-z^{-1})^2}. \]
Thus $\pi(y)=(x_0,x_1)$ intertwines the maps. Advancing $j$ by
two multiplies the two summands by $z^2$ and $z^{-2}$. We have
$z+z^{-1}=H$ in the notation of the introduction and
$t=(x_1-z^{-1}x_0)/(z-z^{-1})$. The involution
$(z,t)\mapsto(z^{-1},t^{-1}(z-z^{-1})^{-2})$ fixes all $x_j$.
Hence $\pi$ has degree two, with poles at $z=\pm1$.
\end{example}

\subsection{The grading by affine slices}
In general we scale the slices independently. For $t\in\Gm^r$
let $(t\cdot y)_v=t_i^{\delta_i(v)}y_v$ on slice $i$.
A rational function $f$ is \emph{homogeneous of degree $\gamma$}
if $f(t\cdot y)=t^\gamma f(y)$ for $\gamma\in\Z^r$. For a
\emph{character}, that is, a Laurent monomial with coefficient one,
the degree is
\[ \deg y^\alpha=\iota^\tr\alpha,\qquad \gamma_v:=\deg y_v=\delta_i(v)e_i, \]
where $e_i$ is the $i$th coordinate vector. Every degree occurs
since the $\delta_i$ are primitive with disjoint supports.
A nonzero homogeneous function of degree $\gamma$ has weight
$\langle\gamma,h\rangle$ at $\iota h$ by scaling. Its initial form
at any weight is again homogeneous of degree $\gamma$, since scaling
commutes with taking initial forms.

Define the matrices
\[ \Xi=-\Sigma\iota^\vee,\qquad \Lambda=\Xi\diag(2q/c_i). \]
Then $R=\iota\Lambda^\tr$ by \eqref{eq:shear}. Since $R$ is
integral and both null vectors on each slice are primitive,
$2q/c_i$ is an integer. The \emph{multipliers} $\lambda_i=y^{\Lambda e_i}$
are therefore characters, explicitly
\begin{equation}\label{eq:characters}
 \lambda_i=\left(
 \frac{\prod_{\epsilon_v=1}y_v^{\delta_i^\vee(v)}}
      {\prod_{\epsilon_v=0}y_v^{\delta_i^\vee(v)}}\right)^{2q/c_i}.
\end{equation}
The multipliers are multiplicatively independent because $\Lambda$
is injective. Each has degree zero since $\Lambda^\tr\iota=0$.
Writing $\lambda=(\lambda_i)_{i=1}^r$, we obtain
\begin{equation}\label{eq:lambda}
 Sy=\lambda(y)\cdot y,\qquad S^*f=\lambda^\gamma f
 \quad\text{if } \deg f=\gamma.
\end{equation}
The map $D$ commutes with the scaling action since $D\iota=\iota$.
Thus $D^*$ preserves degree. It fixes each $\lambda_i$ since
$DS=SD$ and the scaling action is faithful.

Consider an exchange at $v$ on slice $i$ after any number of red
updates. At weight $\iota h$ the red and blue products have weights
$2\delta_i(v)h_i$ and $\delta_i(v)(bh)_i$, respectively. Hence the
ratio of the blue product to the red one has degree
$-\delta_i(v)C^\tr e_i$. We will see that every correction to the
leading monomial has relative degree in the additive semigroup
\begin{equation}\label{eq:monoid}
 \mathcal N=\{-C^\tr k:k\in\Z_{\ge0}^r,\ k\ne0\}.
\end{equation}

\begin{theorem}\label{thm:param}
There is a unique rational map $\pi\colon\Gm^V\dashrightarrow\Gm^V$
over $\Q$ satisfying $F\pi=\pi D$ with finite homogeneous expansions
\begin{equation}\label{eq:pi}
 \pi_v=\sum_{\gamma\in\mathcal S_v}\pi_{v,\gamma},\qquad
 \pi_{v,\gamma_v}=y_v,\qquad
 \mathcal S_v\subseteq\{\gamma_v\}\cup(\gamma_v+\mathcal N).
\end{equation}
Here $\mathcal S_v$ is the \emph{degree support} of $\pi_v$,
the set of degrees with nonzero summand.
If $v$ lies on slice $i$, every $\gamma_v-C^\tr k\in\mathcal S_v$
other than $\gamma_v$ has $k_i>0$.
The summands have poles on the torus only where $\lambda^\nu=1$
for some $\nu\in\mathcal N$. The map is dominant and generically finite.
\end{theorem}

\subsection{The formal equation}
Let $h_*=C^{-1}\one$, where $\one$ has all entries one. We call
$\langle h_*,\gamma\rangle$ the \emph{height} of the degree $\gamma$.
Each $\nu=-C^\tr k$ in \eqref{eq:monoid} has height
$-|k|=-\sum_i k_i$. We work with formal sums of homogeneous rational
functions with only finitely many summands above any given height.
This condition makes products well defined. The geometric series
inverts $1+H$ whenever every term of $H$ has negative height.

\begin{lemma}\label{lem:formal}
There is a unique formal solution
\begin{equation}\label{eq:formal}
 \Phi_v=y_v\left(1+\sum_{\nu\in\mathcal N} h_{v,\nu}\right),
 \qquad F^q\Phi=\Phi S.
\end{equation}
Here $h_{v,\nu}$ is homogeneous of degree $\nu$.
The summands satisfy the pole and support restrictions of
Theorem~\ref{thm:param}, and $F\Phi=\Phi D$.
\end{lemma}

\begin{proof}
Divide each variable by the monomial obtained by red updates
alone. If $H_u$ denotes the resulting quotient before an exchange
at $v$ on slice $i$, then the new quotient $H'_v$ satisfies
\[ H'_vH_v=\prod_u H_u^{A_{vu}}+ y^\alpha\prod_u H_u^{B_{vu}},\qquad \deg y^\alpha=-\delta_i(v)C^\tr e_i. \]
If each $H_u$ is one plus terms of degrees in $\mathcal N$,
then so is $H'_v$. This follows from closure under addition and
the geometric series for $H_v^{-1}$. Starting with all $H_u=1$
we see that the entire term of relative degree zero in
$(F^q)_v/(Sy)_v$ is one. Every contribution from a blue product
has strictly negative relative height.

We solve \eqref{eq:formal} in increasing order of $|k|$. For
$\nu=-C^\tr k$ write $h_\nu=(h_{v,\nu})_{v\in V}$. Divide the
two sides of $F^q\Phi=\Phi S$ coordinatewise by $Sy$. In degree
$\nu$ we obtain the linear system
\[ (\lambda^\nu I-S)h_\nu=g_\nu, \]
where $g_\nu$ depends only on earlier coefficients. Indeed, on
the left only the leading monomial can involve $h_\nu$ at this
order. Expanding it to first order gives $S h_\nu$. On the right
we obtain $\lambda^\nu h_\nu$ by \eqref{eq:lambda}.
The determinant of $\lambda^\nu I-S$ is $(\lambda^\nu-1)^{|V|}\ne0$
since $S$ is unipotent and $\Lambda$ is injective. This determines the
coefficients uniquely at every order. The exchange formula uses
only Laurent monomials and earlier coefficients, so the only
possible poles come from these determinants.

On slice $i$ every contribution to $g_\nu$ either uses a blue
product on that slice or comes from lower orders on the same
slice through red products and division. In the first case $k_i>0$
by the extra monomial above. In the second case $k_i>0$ by induction
on $|k|$. The matrix $\lambda^\nu I-S$ acts separately on each
slice, so this restriction passes to $h_\nu$.

Finally $F\Phi D^{-1}$ has the same leading monomials and the same
allowed degrees. It solves \eqref{eq:formal} because $F$ commutes
with $F^q$ and $D$ with $S$. Uniqueness gives $F\Phi=\Phi D$.
\end{proof}

\subsection{Termination of the series}
We now bound the degrees occurring in the formal solution.
The essential point is that the bound in Proposition~\ref{prop:linear}
is independent of the height at which we truncate the series.

\begin{proof}[Proof of Theorem~\ref{thm:param}]
Fix a nonzero homogeneous term $f$ of degree $\gamma$ in $\Phi_v$.
Its height is $\langle h_*,\gamma_v\rangle-m$ for some $m\ge0$.
For $n\ge1$ consider $F^{qn}\Phi=\Phi S^n$. On the right the term
of degree $\gamma$ at $v$ is $f\,y^{n\Lambda\gamma}$ by
\eqref{eq:lambda}.

On the left each monomial $x^\alpha$ of $(F^{qn})_v$
has $\|\alpha\|\le K_1(1+qn)$ by Proposition~\ref{prop:linear}.
Its height is at most $\langle h_*,\gamma_v\rangle$ by
\eqref{eq:support}, since $\tau$ fixes $\iota h_*$. Substituting
$\Phi$ for $x$ gives $y^\alpha$ times a product of integer powers of
$\Phi_u/y_u$. Every nonconstant term in these factors lowers height
by at least one. Thus at most $m$ corrections can contribute to
degree $\gamma$, even for negative powers. They belong to a finite
set depending on $m$ alone.

For every unit vector $\xi\in\R^V$ the weight of a nonzero sum is at
most the maximum weight of its terms. Comparing the two sides gives
\[ \wt_\xi f+n\langle\xi,\Lambda\gamma\rangle\le K_1(1+qn)+K'_m, \]
where $K'_m$ is independent of $n$. After division by $n$, let
$n\to\infty$ and maximize over $\xi$. We obtain
$\|\Lambda\gamma\|\le qK_1$ for every degree that occurs.
Since $\Lambda$ is injective and integral, only finitely many
such degrees exist.

Thus $\Phi$ defines a rational map $\pi$. It satisfies the required
identity and is unique by Lemma~\ref{lem:formal}. For $w=\iota h$ with
$h\in\cC^\circ$, every correction in \eqref{eq:pi} has strictly
negative relative weight. Thus $\init_w\pi_v=y_v$. Substitution
in a nonzero polynomial preserves the terms of highest weight,
so $\pi$ is dominant.
Equality of transcendence degrees makes the finitely generated
field extension finite.
\end{proof}

\section{Conserved recurrences}\label{sec:recurrence}

We identify $K=\Q(x)$ with its image in $E=\Q(y)$ under $\pi^*$,
writing $\pi^*f$ to emphasize the expression in $y$.
By Theorem~\ref{thm:param} the extension $E/K$ is finite,
hence separable in characteristic zero. The automorphism $\sigma=D^*$ of $E$ restricts to
$F^*$ on $K$.

\subsection{Finite homogeneous expansions}
Let $E_\gamma$ be the space of homogeneous rational functions
of degree $\gamma$ in $E$, together with zero. In the ring
$\mathscr L=\bigoplus_{\gamma\in\Z^r}E_\gamma$ every nonzero
homogeneous element is a unit. In particular $E_0$ is a field.
By \eqref{eq:lambda}, $S^*$ acts on $E_\gamma$ by the scalar
$\lambda^\gamma\in E_0$.

\begin{lemma}\label{lem:denom}
Suppose $b\in E$ and all $(S^n)^*b$, $n\ge0$, lie in
$\mathscr L[Z^{-1}]$ for some nonzero $Z\in\mathscr L$.
Then $b\in\mathscr L$. In particular the fixed field of $S^*$
is $E_0$.
\end{lemma}

\begin{proof}
Write $Z=\sum_\gamma Z_\gamma$ as a finite sum of nonzero
homogeneous terms. Since $S^*$ preserves $\mathscr L$, we have
$b\in\mathscr L[Z_n^{-1}]$ for
\[ Z_n=(S^{-n})^*Z=\sum_\gamma Z_\gamma(\lambda^{-\gamma})^n. \]
The radical of the ideal $\{a\in\mathscr L:ab\in\mathscr L\}$
therefore contains every $Z_n$. The ratios $\lambda^{-\gamma}$
are distinct, so Vandermonde inversion over $E_0$ shows that
the radical contains each $Z_\gamma$. These are units, whence
the ideal contains one.

If $S^*b=b$, we may take for $Z$ any polynomial denominator
of $b$. Thus $b\in\mathscr L$, and only degree zero can occur
since $\lambda^\gamma=1$ implies $\gamma=0$.
\end{proof}

Whenever $\pi^*f\in\mathscr L$, we write
$\pi^*f=\sum_{\gamma\in\mathcal S_f} f_\gamma$, where
$\mathcal S_f$ is the set of degrees with $f_\gamma\ne0$.
For $f=x_v$ this is \eqref{eq:pi}, with
$\mathcal S_f=\mathcal S_v$ and $f_\gamma=\pi_{v,\gamma}$.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:upper}
For $0\ne f\in K$ the following conditions are equivalent.
\begin{enumerate}
\item The sequence $a_f$ satisfies a linear recurrence over $K$.
\item The rational functions $a_f(n)$ for $n\ge0$ are all regular
on a common nonempty Zariski open subset of the initial torus.
\item We have $\pi^*f\in\mathscr L$.
\end{enumerate}
Every nonzero $f\in\cU$ satisfies these conditions. Whenever
they hold, the minimal polynomial at step $q$ is
\begin{equation}\label{eq:roots}
 P_{f,q}(X)=\prod_{\gamma\in\mathcal S_f}(X-\lambda^\gamma).
\end{equation}
\end{proposition}

\begin{proof}
Given a recurrence, choose an open set on which the coefficients
and the first $dm$ terms are regular, where $d$ is the step and
$m$ the order. The recurrence is monic, so all subsequent terms
are regular there. This proves (1) implies (2).

Under (2) we may shrink to a principal open set, so all $a_f(n)$
for $n\ge0$ lie in $\Q[x][z^{-1}]$ for one nonzero polynomial $z$,
which we take divisible by $\prod_v x_v$. Since $\pi_v\in\mathscr L$,
the pullbacks of $a_f(qn)$ lie in $\mathscr L[(\pi^*z)^{-1}]$.
They equal $(S^n)^*(\pi^*f)$, so Lemma~\ref{lem:denom} gives (3).
For $f\in\cU$, condition (2) holds on the whole initial torus.

Finally, (3) and \eqref{eq:lambda} give
\begin{equation}\label{eq:geometric}
 a_f(qn)=\sum_{\gamma\in\mathcal S_f} f_\gamma\,(\lambda^\gamma)^n.
\end{equation}
The ratios are distinct by injectivity of $\Lambda$. Geometric
sequences with distinct nonzero ratios are linearly independent
by the Vandermonde determinant. Hence \eqref{eq:geometric}
determines the pairs of ratios and coefficients up to permutation.
Every $K$-embedding of $E$ into an algebraic closure permutes these
pairs. Thus the product in \eqref{eq:roots} belongs to $K[X]$
and is minimal already on this subsequence. Applying
$\sigma^j$ gives the same ratios on every other residue class
because $\sigma$ fixes the multipliers. This proves (1) and
\eqref{eq:roots}.
\end{proof}

For instance, the reciprocal of $x_0$ in Example~\ref{ex:kronecker}
is Laurent in the initial cluster but fails (3). Its pullback
$1/(t+t^{-1}(z-z^{-1})^{-2})$ is not a Laurent polynomial in
$t$ over $\Q(z)$, so $(1/x_{2n})_{n\in\Z}$ satisfies no linear
recurrence over $K$.

\subsection{The splitting field}

\begin{corollary}\label{cor:splitting}
The field $E$ is the splitting field over $K$ of the polynomials
$P_{v,q}$ for $v\in V$.
\end{corollary}

\begin{proof}
All roots lie in $E$ by \eqref{eq:roots}. Conversely, solving
\eqref{eq:geometric} for $f=x_v$ and $0\le n<|\mathcal S_v|$
recovers each $\pi_{v,\gamma}$ in the splitting field. These
include all $\pi_{v,\gamma_v}=y_v$.
\end{proof}

Let $G=\operatorname{Gal}(E/K)$. By primitivity the degrees
$\gamma_v$ generate $\Z^r$. Thus the roots of the $P_{v,q}$
together generate the multiplicative group of all $\lambda^\gamma$,
$\gamma\in\Z^r$. Each $g\in G$ induces a lattice automorphism $M_g$
with
\begin{equation}\label{eq:action}
 g(\lambda^\gamma)=\lambda^{M_g\gamma},\quad
 g(\pi_{v,\gamma})=\pi_{v,M_g\gamma},\quad
 g(y_v)=\pi_{v,M_g\gamma_v}.
\end{equation}
The action is faithful by Corollary~\ref{cor:splitting}.
The last formula shows that $g$ sends a character of degree $\gamma$
to a homogeneous function of degree $M_g\gamma$.
Also $g$ commutes with $\sigma$, as one sees on $K$ and the
multipliers, which together generate $E$.

\subsection{Integrality of the coefficients}

We use a two-sided version of the \emph{Fatou property} for linear
recurrences \cite[pp.~8-1--8-2]{Chabert}. We give the argument
for all steps at once.

\begin{lemma}\label{lem:lattice}
Let $A_0$ be a Noetherian normal domain with fraction field $K_0$.
Suppose a two-sided sequence in $A_0$ satisfies a nonzero linear
recurrence over $K_0$. For every $d\ge1$ the monic polynomial of
least degree annihilating the sequence in the shift $U^d$ belongs
to $A_0[X]$ and has unit constant term.
\end{lemma}

\begin{proof}
Let $V_0$ be the $K_0$-span of all translates and $M_0$ their
$A_0$-span. Write the given relation as a polynomial in $U$ and
cancel any initial power of $U$, which is invertible. If the
remaining degree is $s$, every sequence in $V_0$ is determined
by its entries in any $s$ consecutive positions. Thus $M_0$
embeds in $A_0^s$ and is finitely generated.

Both $U^d$ and $U^{-d}$ preserve $M_0$. By the determinant trick,
each satisfies a monic polynomial over $A_0$ on $M_0$, hence
on $V_0$. Indeed, express the images of a finite generating set
in terms of those generators and apply Cayley--Hamilton to the
resulting matrix. The minimal polynomial of $U^d$ on $V_0$ is the
one in the assertion, since every relation on the original sequence
holds on all translates. Its roots and their inverses are integral
over $A_0$. Normality now gives the assertion for the coefficients
and the inverse of the constant term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integrability}]
Proposition~\ref{prop:upper} proves the criterion and gives
a recurrence in $U^q$. Now let $0\ne f\in\cU$. All terms of
$a_f$ lie in $\cU$, so Lemma~\ref{lem:lattice} applies in the
Laurent ring of each cluster.
Applying $F^*$ to a relation for $a_f$ gives a relation of the
same order for $Ua_f$, which has the same annihilators as $a_f$.
By uniqueness, $F^*$ fixes every coefficient of $P_{f,d}$.

The only common units of all cluster Laurent rings are $\pm1$.
Indeed, in the initial cluster such a unit is a signed monomial.
Mutation at a variable with nonzero exponent introduces a nonzero
power of the exchange polynomial. This polynomial has two distinct
terms since every vertex has a red neighbor, so it is a nonunit
in the adjacent Laurent ring. Thus $P_{f,d}(0)=\pm1$. At $d=q$
the product of the roots is also a character by \eqref{eq:roots},
hence equals one.

Finally, Euclidean division shows that $P_{f,d}$ divides every
annihilator in $U^d$. If $P_{f,d}$ of degree $m$ is not normalized,
its constant term is $(-1)^{m+1}$. A normalized multiple of degree
$m+1$ must therefore have monic linear quotient with constant term
one. This gives $Q_{f,d}=(X+1)P_{f,d}$ and proves uniqueness.
\end{proof}

\subsection{The cover and its invariants}
For $w\in\iota\cC^\circ$, substitution of $\pi$ preserves distinct
leading monomials since $\init_w\pi_v=y_v$. In particular, if
$\pi^*f$ has degree zero, it equals its own initial form and
\begin{equation}\label{eq:initial}
 \pi^*f=(\init_w f)(y)\qquad(w\in\iota\cC^\circ).
\end{equation}

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:etale}
The logarithmic Jacobian determinant of $\pi$ is one. After
restriction to nonempty open subsets, $\pi$ is a finite \'etale
Galois cover with group $G$.
\end{proposition}

\begin{proof}
For a rational map $\varphi$ between tori of the same dimension
let $J_\varphi$ be the determinant of the matrix with entries
$(y_k/\varphi_v)\partial\varphi_v/\partial y_k$. Each mutation
and each red update has logarithmic Jacobian determinant $-1$.
The chain rule applied to $F^q\pi=\pi S$ gives
$J_\pi\circ S=J_\pi$, so $J_\pi$ has degree zero by
Lemma~\ref{lem:denom}.
Its initial form at $\iota h$ for $h\in\cC^\circ$ is one,
since logarithmic differentiation of \eqref{eq:pi} gives
the identity matrix up to terms of strictly negative weight.
Thus $J_\pi=1$.

Choose a nonempty principal open subset of the $y$-torus on
which $\pi$ maps regularly to the $x$-torus. Its coordinate ring
has finitely many generators over $\Q[x_v^{\pm1}:v\in V]$.
Inverting a common denominator for the coefficients of their
monic minimal polynomials over $K$ makes the map finite. It is
\'etale since $J_\pi=1$. The resulting ring on the $y$-side is
normal, hence is the integral closure of the localized Laurent
ring in $E$. The Galois action therefore extends to this cover.
\end{proof}

\section{Tropical scattering and the Weyl group}\label{sec:scattering}

\subsection{Lifting weights}
Let $\Pi\colon\R^V\to\R^V$ be the tropicalization of $\pi$.

\begin{lemma}\label{lem:lift}
The map $\Pi$ is surjective and for every nonzero rational function
$f\in K$ we have
\begin{equation}\label{eq:weight}
 \wt_u(f\circ\pi)=\wt_{\Pi(u)} f\qquad (u\in\R^V).
\end{equation}
In particular $\tau\Pi=\Pi D$.
\end{lemma}

\begin{proof}
Take a common refinement of the normal fans of the Newton
polytopes of the numerators and denominators of the $\pi_v$.
On the interior of each full-dimensional cone the initial forms
of these rational functions are scalar multiples of monomials.
Their exponent matrix represents $\Pi$ there. It has determinant
one by Proposition~\ref{prop:etale}. Indeed, along $y_k=s^{-u_k}$
the logarithmic derivatives tend to the corresponding exponents
as $s\to0^+$. Distinct monomials in the numerator or denominator
of $f$ therefore remain distinct under leading substitution.
This proves \eqref{eq:weight} on the interiors and hence everywhere
by continuity. Applying it to the coordinates of $F$ and using
$F\pi=\pi D$ gives $\tau\Pi=\Pi D$.

The image of $\Pi$ is a finite union of closed full-dimensional cones.
On a common facet the two incident matrices agree, and their
determinants have the same sign. Hence the two cones map to opposite
sides of the image hyperplane. Every point in the relative interior
of the facet maps to an interior point of the image. The boundary of
the image is thus contained in the union of the images of faces of
codimension at least two. Such a finite union cannot separate two
nonempty open sets in $\R^V$, since one can join generic points of
those sets by a polygonal path avoiding the union. The image is closed
and has nonempty interior, so it is all of $\R^V$.
\end{proof}

By Lemma~\ref{lem:lift}, for any tropical initial state $X$ we
can choose $u$ with $\Pi(u)=X$. Then
\begin{equation}\label{eq:line}
 \tau^{qn} X=\Pi(S^n u)=\Pi(u+nRu)\qquad(n\in\Z).
\end{equation}
In particular $\tau^{qn}X$ is eventually affine in $n$ in both
directions. Its limiting slopes are determined by $\Pi$ on
$\operatorname{im}R=\iota\R^r$.

\subsection{The action on the space of slice velocities}
Write $p(h)=\Pi(\iota h)$ and let
$\mathcal G=\{M_g^\tr:g\in G\}$ act on $\R^r$. We first describe
the fibers of $p$. By \eqref{eq:pi},
\begin{equation}\label{eq:dominance}
 p(h)_v=\max_{\gamma\in \mathcal S_v}\langle\gamma,h\rangle,\qquad
 p(h)=\iota h\quad(h\in\cC).
\end{equation}
For the first equality, a homogeneous term of degree $\gamma$
has weight $\langle\gamma,h\rangle$. Terms of different degrees
cannot cancel, even at a tie, as one sees by scaling the slices.
The second equality follows from \eqref{eq:monoid}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:fibers}
The fibers of $p$ are the $\mathcal G$-orbits.
\end{lemma}

\begin{proof}
Each $\mathcal S_v$ is invariant under the $M_g$ by \eqref{eq:action}, so
$p$ is constant on orbits. Suppose $p(h)=p(h')$. By \eqref{eq:weight}
the weights at $\iota h$ and $\iota h'$ agree on $K$.
Choose $\alpha\in\Z^r$ so that $\langle\alpha,\cdot\rangle$
separates the distinct points in the union of the two orbits.
This excludes only finitely many proper hyperplanes. For a character
$\chi$ of degree $\alpha$ consider $\operatorname{Tr}_{E/K}(\chi^2)$.
By \eqref{eq:action} its weight at $\iota h$ is
\[ \wt_{\iota h}\sum_{g\in G}g(\chi)^2=2\max_{g\in G}\langle\alpha,M_g^\tr h\rangle. \]
Indeed, the initial forms of the terms of largest weight are
squares of nonzero rational functions over $\Q$, so they cannot
cancel. The trace has the same weight at $\iota h'$. Thus the
two maxima occur at the same point, and the orbits coincide.
\end{proof}

\subsection{The walls of the dominant chamber}
The diagonal entries $C_{ii}$ are one or two by the spectral
bound on $b$. The matrix $\widehat C$ with entries $2C_{ik}/C_{ii}$
is a Cartan matrix of finite type. Its symmetrization by
$\mathsf W\diag(C_{ii}/2)$ is the positive definite matrix
$\mathsf W C$. In simple-root coordinates the simple reflections
of its Weyl group $\cW$ are
\[ s_i h=h-\frac{2(Ch)_i}{C_{ii}}e_i. \]
Thus $\cC$ is the closed \emph{dominant chamber}. We write $h^+$
for the unique point of $\cW h$ in $\cC$.
For the facts on finite root systems used here and below see
\cite[Chapters~V and~VI]{Bourbaki}.

\begin{theorem}\label{thm:weyl}
We have $\mathcal G=\cW$ and $p(h)=\iota h^+$.
In particular $\operatorname{Gal}(E/K)\simeq\cW$ and the generic degree
of $\pi$ is $|\cW|$.
\end{theorem}

\begin{proof}
First we show that $p(h)\in\iota\cC$ for every $h$. Since
$D\iota h=\iota h$ and $\tau\Pi=\Pi D$, the state $X=p(h)$ is
fixed by $\tau$. Both color updates must therefore fix their own
coordinates, so $2X=\max(AX,BX)$. The nonnegative vector $(2I-A)X$
is orthogonal to the strictly positive vector $\sum_i\delta_i^\vee$.
Hence $X=\iota h'$ and $Ch'\ge0$. By \eqref{eq:dominance} we have
$p(h)=p(h')$, so $h'\in\mathcal G h$ by Lemma~\ref{lem:fibers}.

Fix $i$ and choose a point in the relative interior of the $i$th
wall of $\cC$. Consider nearby $h$ with $(Ch)_i<0$. All other
entries of $Ch$ stay positive. At a vertex $v$ on slice $j$,
formula~\eqref{eq:dominance} gives
\[ \delta_j(v)h'_j=\delta_j(v)h_j+ \max_{\gamma_v-C^\tr k\in\mathcal S_v}(-\langle k,Ch\rangle), \]
where the maximum includes $k=0$. The supports are finite. At the
chosen point of the wall every $k$ with a positive entry outside
$i$ gives a strictly negative value, so this remains true nearby.
By Theorem~\ref{thm:param} every nonzero $k$ on slice $j$ has
$k_j>0$. Thus $h'_j=h_j$ for $j\ne i$. On slice $i$ only multiples
of $e_i$ can contribute, and the largest multiple gives the maximum.

Consequently $h'=h-c(Ch)_i e_i$ for some fixed $c\ge0$ on a
nonempty open set. This linear map belongs to $\mathcal G$.
Indeed, at each point of the open set it agrees with one of
finitely many elements of $\mathcal G$, and a finite union of
proper subspaces has empty interior. The map fixes the wall
pointwise and acts on the quotient by $1-cC_{ii}$. This scalar
is nonpositive since $(Ch')_i\ge0$. It has finite multiplicative
order, so it equals $-1$. The map is therefore $s_i$.

It follows that $\cW\subseteq\mathcal G$ and
$p(h)=p(h^+)=\iota h^+$. By Lemma~\ref{lem:fibers} the two groups
have the same orbits. Applying the same finite union argument to
each element of $\mathcal G$ proves equality. The map
$g\mapsto M_{g^{-1}}^\tr$ is the required isomorphism.
\end{proof}

\begin{corollary}\label{cor:polytope}
The convex hull of $\mathcal S_v$ is the convex hull of
$\{w^\tr\gamma_v:w\in\cW\}$.
\end{corollary}
\begin{proof}
The orbit belongs to $\mathcal S_v$ by \eqref{eq:action}. For each $h$ choose
$w\in\cW$ with $wh=h^+$. The support function in \eqref{eq:dominance}
is $\langle w^\tr\gamma_v,h\rangle$ by Theorem~\ref{thm:weyl}.
\end{proof}

\subsection{Separation and a uniform bound}
Call an update at $v$ a \emph{blue mutation} if
$(Bu_j)_v>(Au_j)_v$. We can bound the
number of such mutations by following any vertex of the same slice.

\begin{proposition}\label{prop:count}
For any two vertices $v,w$ on the same affine slice, the total
number of blue mutations at $v$ over all $j\in\Z$ is at most
$2q(|\mathcal S_w|-1)$.
\end{proposition}

\begin{proof}
Write $m=2q$ and $f_j=[(B-A)u_j]_+$, with positive part taken
coordinatewise. Thus $u_{j+1}=Au_j-u_{j-1}+f_j$. For the red
recurrence let $L_0=0$, $L_1=I$ and $L_{a+1}=AL_a-L_{a-1}$.

All $L_a$ are entrywise nonnegative for $a\ge0$. To see this,
start with a coordinate vector $e_v$ and update alternate colors
by the red rule, beginning with the color opposite to $v$.
After $a$ updates of whole colors the state is
$L_a e_v+L_{a+1}e_v$. The summands have disjoint color supports.
Their sum is a real root for $2I-A$, since each update is a
product of simple reflections. Its entries have one sign
\cite[Chapters~1 and~5]{Kac}. The pairing with $\delta_i^\vee$
on the slice $i$ of $v$ is $(2a+1)\delta_i^\vee(v)>0$, so the
entries are nonnegative.

Solving forward and backward from time $k$ gives
\begin{equation}\label{eq:excess}
 u_{k+m}-2u_k+u_{k-m}
   =\sum_{|j-k|<m} L_{m-|j-k|} f_j.
\end{equation}
Indeed, forward iteration gives
\[ u_{k+m}=L_m u_{k+1}-L_{m-1}u_k+\sum_{a=1}^{m-1}L_{m-a}f_{k+a}. \]
Add the backward formula and use $u_{k+1}+u_{k-1}=Au_k+f_k$.
The homogeneous part is $2u_k$ since $S+S^{-1}=2I$ by
\eqref{eq:shear}.

Suppose $f_j(v)>0$. We choose $k$ of the parity of $w$ so that
the $w$-coordinate in \eqref{eq:excess} is strictly positive.
For opposite colors take $k=j$. For distinct vertices of the same
color take $k=j-1$. Indeed, apply \eqref{eq:shear} to the red
solution starting at $0,e_v$, interchanging colors if necessary.
With $d=2q\delta_i^\vee(v)/c_i$ we get
\[ L_m e_v=d(\delta_i)_{1-\epsilon_v},\qquad L_{m-1}e_v=d(\delta_i)_{\epsilon_v}-e_v. \]
Here subscripts denote restriction to a color, and the second
identity follows from $L_{m-1}=AL_m-L_{m+1}$.
For $w=v$ take $k=j-m+1$, using $L_1=I$.
In each case distinct times $j$ give distinct $k$.

There are $q$ possible residue classes of $k$ modulo $m$.
On each, the values at $w$ are samples at integers of a maximum
of $|\mathcal S_w|$ affine functions. Indeed, by \eqref{eq:line}
applied to the corresponding initial state these values are
$\Pi_w(u+nRu)$ for some $u$. In \eqref{eq:pi} each homogeneous
summand has affine weight along this line since $Ru\in\iota\R^r$.
Ties cause no cancellation, as their initial forms have distinct
degrees. Each breakpoint of the maximum lies in at most two
intervals $(n-1,n+1)$, and a strict second difference requires a
breakpoint in that interval. This gives the bound.
\end{proof}

In particular the slices separate in both time directions.
For generic data these are the $\Delta$-mutations of
\cite[\S6]{Chin}, with the transposed adjacency matrices in
Chin's convention. Chin \cite[Conjecture~6.4]{Chin} proposes the
bound $h_\Delta |V|$ for their total number, where $h_\Delta$ is
the common Coxeter number of the blue components.
The positive Perron vector of $A+B$ restricts to a Perron vector
with the same eigenvalue for $B$ on each component. This eigenvalue
is $2\cos(\pi/h_\Delta)$ \cite[proof of Corollary~3.15]{Chin}.
Proposition~\ref{prop:count} gives a uniform bound and leaves the
proposed constant open.

\Needspace{7\baselineskip}
\subsection{The incoming and outgoing speeds}

\begin{proof}[Proof of Theorem~\ref{thm:scattering}]
Proposition~\ref{prop:count} gives separation and the uniform bound.
For $X=\Pi(u)$ write $Ru=\iota h$. By \eqref{eq:line} and
Theorem~\ref{thm:weyl},
\[ \lim_{n\to\infty}\frac{\tau^{qn}X}{n}=\iota h^+,\qquad \lim_{n\to\infty}\frac{\tau^{-qn}X}{n}=\iota(-w_0 h^+), \]
where $w_0$ is the longest element of $\cW$. Indeed $-w_0$ preserves
the dominant chamber. It permutes the simple roots and is the
identity except in types $A_r$ for $r\ge2$, $D_r$ for odd $r$,
and $E_6$.

We check that this permutation agrees with $\eta$ from the
introduction. If $\widehat C$ is simply laced of rank at least two,
then every $C_{ii}=2$. Indeed, $C_{ii}=1$ would force all entries
in the $i$th row of $\widehat C$ to be even. Thus $b$ is the
adjacency matrix of a finite Dynkin tree. For adjacent slices $i,k$
write $B$ between the two slices as maps $M$ from slice $k$ to
slice $i$ and $N$ from slice $i$ to slice $k$.
Then $M\delta_k=\delta_i$ and $N\delta_i=\delta_k$
on the respective slices. The supports of $M$ and $N$ are transposes
of one another. Thus $MN$ has positive integral diagonal entries,
and $MN\delta_i=\delta_i$ forces $MN=I$ by positivity of $\delta_i$.
Likewise $NM=I$, so $M,N$ are inverse permutation matrices.
By $AB=BA$ the permutation identifies the two red matrices,
including their edge multiplicities in both directions.
Making these identifications along the tree gives the tensor
product. Conversely, for a tensor product $b$ is the adjacency
matrix of its finite factor.

Finally, summing the constant increments of
$\langle\delta_i^\vee,u_j\rangle$ over $2q$ time units in each
direction gives
\[ s_i^+=\frac{c_i}{2q}(h^+)_i,\qquad s_i^-=\frac{c_i}{2q}(-w_0h^+)_i. \]
Slices exchanged by $\eta$ are isomorphic and have equal $c_i$.
This proves the speed formula.
\end{proof}

\section{Positive initial data}\label{sec:positive}

For $y\in\R_{>0}^V$ write $h(y)=\log\lambda(y)$, with logarithms
taken coordinatewise. Then $R\log y=\iota h(y)$. We consider the
inverse image of the open dominant chamber
\[ \Omega=\{y\in\R_{>0}^V:h(y)\in\cC^\circ\}. \]
It is nonempty by \eqref{eq:shear} and invariant under $D$ and
$D^{-1}$. For $\nu\in\mathcal N$ we have $0<\lambda^\nu<1$ on
$\Omega$, so the summands in \eqref{eq:pi} have no poles there.
Scaling the slices by positive numbers preserves $\Omega$, since
the multipliers have degree zero.

\begin{theorem}\label{thm:positive}
The map $\pi$ restricts to a real analytic diffeomorphism of
$\Omega$ onto $\R_{>0}^V$. If $f$ is universally positive, each
homogeneous summand $f_\gamma$ of $\pi^*f$ is strictly positive
on $\Omega$.
\end{theorem}

\subsection{Positive Laurent approximations}
Proposition~\ref{prop:linear} gives a Lipschitz bound for the
iterates in logarithmic coordinates. The gradient of the logarithm
of a Laurent polynomial with positive coefficients at $e^X$,
taken with respect to $X$, is a convex combination of its exponents. Thus
$X\mapsto\log F^k(e^X)$ has Lipschitz constant $O(1+|k|)$.

\begin{lemma}\label{lem:approx}
For $y\in\Omega$ we have $\pi(y)>0$ and
$\lim_{n\to\infty} F^{-qn}(S^n y)=\pi(y)$.
If $f$ is universally positive, then $f_\gamma>0$ on $\Omega$
for every $\gamma\in\mathcal S_f$.
\end{lemma}

\begin{proof}
Fix $y\in\Omega$. Replacing $y$ by $S^ny$ multiplies the ratio
$\pi_{v,\gamma_v+\nu}/y_v$ by $(\lambda^\nu)^n$.
Hence $\pi(S^n y)$ is positive for all sufficiently large $n$ and
\begin{equation}\label{eq:estimate}
 \log\pi(S^n y)=S^n\log y+O(e^{-\kappa n})
\end{equation}
for some $\kappa>0$. Both sides of the rational identity
$\pi=F^{-qn}\pi S^n$ are regular at $y$ for these $n$, since all
mutations are defined at positive points. This proves $\pi(y)>0$.
Applying the Lipschitz bound for the inverse iterates to
\eqref{eq:estimate} gives
\[ \big\|\log F^{-qn}(S^n y)-\log\pi(y)\big\| =O\big((1+n)e^{-\kappa n}\big). \]

Suppose $f$ is universally positive. Then
$f^{(n)}=f\circ F^{-qn}\circ S^n$ is a Laurent polynomial in $y$
with nonnegative coefficients. Indeed, $(F^{-qn})^*f$ is universally
positive and $S^n$ is monomial. We have just proved that $f^{(n)}$
converges pointwise to $\pi^*f$ on $\Omega$.

To isolate $f_\gamma$, choose $t_*\in\R_{>0}^r$ so that the
numbers $t_*^\beta$ for $\beta\in\mathcal S_f$ are distinct.
Let $L_\gamma$ be the Lagrange polynomial taking value one at
$t_*^\gamma$ and zero at the other points. Write
$L_\gamma(X)^2=\sum_j c_jX^j$. Since $\Omega$ is stable under
positive scaling,
\[ \lim_{n\to\infty}\sum_j c_j f^{(n)}(t_*^j\cdot y)=\sum_j c_j(\pi^*f)(t_*^j\cdot y)=f_\gamma(y). \]
In particular $f_\gamma$ is regular on $\Omega$. On the left,
each monomial of degree $\alpha$ acquires the factor
$L_\gamma(t_*^\alpha)^2$. The square ensures nonnegativity
even for degrees outside $\mathcal S_f$.

In logarithmic coordinates $Y=\log y$, H\"older's inequality
passes to the limit $b=f_\gamma$ and gives
\[ b(e^{(1-s)Y+sY'})\le b(e^Y)^{1-s}b(e^{Y'})^s\qquad(0<s<1). \]
Since $\log\Omega$ is open and convex, the line segment from a
zero to any other point extends slightly beyond the second point.
The inequality would then force $b$ to vanish throughout $\Omega$,
which is impossible for a nonzero rational function.
\end{proof}

\subsection{The image of the positive chamber}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
By Lemma~\ref{lem:approx} and Proposition~\ref{prop:etale},
$\pi$ maps $\Omega$ into the positive orthant and is a local
analytic diffeomorphism there. We can recover $y$ from $x=\pi(y)$
by \eqref{eq:estimate}, since $S^{-n}=I-nR$ gives
\[ \log y=\lim_{n\to\infty}S^{-n}\log F^{qn}(x). \]
This proves injectivity. The image is open, so it remains to
prove that it is closed in the positive orthant.

Suppose $x^{(a)}=\pi(y^{(a)})$ converges to a positive point $x$,
where $y^{(a)}\in\Omega$. For each vertex $v$ and $0\le k<q$,
\[ a_v(k+qn)(x^{(a)})=\sum_{\gamma\in\mathcal S_v} \pi_{v,\gamma}(D^k y^{(a)})\,\lambda(y^{(a)})^{n\gamma}. \]
The coefficients are positive by Lemma~\ref{lem:approx} and bounded
by the value at $n=0$. The ratios are roots of the monic polynomial
$P_{v,q}$ at $x^{(a)}$. Its coefficients converge and its constant
term is $\pm1$ by Theorem~\ref{thm:integrability}. Thus the ratios
stay bounded and bounded away from zero. Passing to a common
subsequence and discarding zero coefficients in the limit, we
obtain at $x$ a nonempty positive sum of geometric sequences for
every $v,k$.

Let $\ell_j$ be the vector of logarithms of $T_v(j)$ evaluated at
$x$, extended by zero on the other color. Factoring out the largest
ratio in each sum gives, for $0\le c<2q$ and some $\kappa>0$,
\begin{equation}\label{eq:asymptotic}
 \ell_{2qn+c}=nL_c+b_c+O(e^{-\kappa n}).
\end{equation}
On the updated color we have
\[ f_j:=\ell_{j+1}-A\ell_j+\ell_{j-1} =\log\big(1+\exp((B-A)\ell_j)\big)>0. \]
Extend $f_j$ by zero on the other color. With
$\delta_*=\sum_i\delta_i^\vee$, the sequence
$\langle\delta_*,\ell_j\rangle$ has second differences
$\langle\delta_*,f_j\rangle\ge0$. By \eqref{eq:asymptotic} it
grows at most linearly as $j\to\infty$, so its increments converge.
Since $\delta_*>0$ and $f_j\ge0$, we conclude that $f_j\to0$.

On each residue class the affine part of $f_j$ must vanish.
Consequently the affine parts of \eqref{eq:asymptotic} solve
the red recurrence exactly. Starting them at $u=b_0+b_1$ gives
\[ \log F^{qn}(x)=S^nu+O(e^{-\kappa n}). \]
Write $Ru=\iota h$. The red updates fix $\iota h$, so $L_c$
is its restriction to color $c\bmod 2$. On the opposite color
$(A-B)\ell_{2qn+c}$ tends to $+\infty$ because $f_{2qn+c}\to0$.
By \eqref{eq:asymptotic} its slope in $n$ must be strictly positive.
This slope is the restriction of $\iota Ch$ to that color.
Taking both parities gives $Ch>0$.

Thus $y=e^u$ lies in $\Omega$. The Lipschitz estimate for $F^{-qn}$
gives $\|\log x-\log F^{-qn}(S^ny)\|=O((1+n)e^{-\kappa n})$.
Lemma~\ref{lem:approx} now yields $x=\pi(y)$. The image is nonempty,
open and closed in the connected positive orthant, as required.
\end{proof}

\Needspace{10\baselineskip}
\section{Minimum order and shortest time span}\label{sec:intervals}

\subsection{A finite Fourier expansion}
Let $0\ne f\in\cU$. For each root $\lambda^\gamma$ of $P_{f,q}$
in \eqref{eq:roots} we determine which of its $q$th roots occur
at step one.
Work in $\C(y_v^{1/q}:v\in V)$ and write
$r_\gamma=y^{\Lambda\gamma/q}$, taking positive roots at positive
$y$. Let $\mu_j$ denote the group of $j$th roots of unity.
For $\gamma\in\mathcal S_f$ the sequence $r_\gamma^{-n}\sigma^n f_\gamma$
is $q$-periodic by \eqref{eq:lambda}. Its \emph{Fourier support}
$\mathcal A_{f,\gamma}$ consists of the $\zeta\in\mu_q$ for which
\[ c_{f,\gamma,\zeta}=\frac1q\sum_{j=0}^{q-1}\zeta^{-j}r_\gamma^{-j}\sigma^j f_\gamma \]
is nonzero as a function. Fourier inversion shows that each
support is nonempty, and complex conjugation shows that it is
stable under inversion. If $f$ is universally
positive, then $c_{f,\gamma,1}>0$ on $\Omega$ by
Theorem~\ref{thm:positive}, since $D$ preserves $\Omega$. Thus
$1\in\mathcal A_{f,\gamma}$ in that case. For $f=x_v$ we also
write $\mathcal A_{v,\gamma}$.

\begin{proposition}\label{prop:allsteps}
For every $d\ge1$ the polynomial $P_{f,d}$ has no repeated roots
over an algebraic closure of $K$. Its root set is
\begin{equation}\label{eq:spectrum}
 \bigcup_{\gamma\in \mathcal S_f}\{r_\gamma^d\zeta^d:\zeta\in \mathcal A_{f,\gamma}\}.
\end{equation}
\end{proposition}

\begin{proof}
Fourier inversion gives
\[ a_f(n)=\sum_{\gamma\in \mathcal S_f}\ \sum_{\zeta\in \mathcal A_{f,\gamma}} c_{f,\gamma,\zeta}(\zeta r_\gamma)^n. \]
The ratios $\zeta r_\gamma$ are pairwise distinct, since their
$q$th powers distinguish the degrees. Applying $P(U^d)$ multiplies
each term by $P((\zeta r_\gamma)^d)$. By linear independence of the
geometric sequences, $P(U^d)a_f=0$ precisely when $P$ vanishes on
\eqref{eq:spectrum}. Here we use the relation at every starting
index $n$. Restricting to one residue class could allow cancellation
when two $d$th powers coincide. Finally, field extension preserves
the rank of every finite family of translates, since independence
can be tested by a finite minor. Thus the minimal polynomial is
unchanged by the extension.
\end{proof}

\begin{proof}[Proof of the order and root assertions of Theorem~\ref{thm:spectrum}]
Let $d_f$ be the least common multiple of the orders of all roots
of unity in the Fourier supports of $f$. Thus $d_f\mid q$.
Different degrees give disjoint sets in \eqref{eq:spectrum}
because their multipliers have nonconstant ratio. Hence
$\deg P_{f,d}\ge|\mathcal S_f|$ for every $d$.

At a positive initial point take the unique lift in $\Omega$.
The factorization of $P_{f,d}$ specializes there, since the
coefficients are Laurent in $x$ and the roots are monomials
in $y^{1/q}$ times roots of unity. All roots are positive if and
only if $\zeta^d=1$ for every $\zeta$ in the Fourier supports,
that is, if and only if $d_f\mid d$.

At such a step there is just one root per degree, so the order
is minimal. Fourier inversion at $0$ and $d$ gives
\begin{equation}\label{eq:root-ratio}
 \rho_\gamma:=r_\gamma^d=\frac{\sigma^d f_\gamma}{f_\gamma}\in E,\qquad
 \rho_\gamma^q=\lambda^{d\gamma}.
\end{equation}
Each $\rho_\gamma$ is a character of the $y$-torus. Indeed, by
unique factorization a rational function whose $q$th power is
a character is a character times a root of unity, and $r_\gamma^d$
is positive. The product of the roots is a sign by
Theorem~\ref{thm:integrability}, hence equals one. Thus
$P_{f,d}=Q_{f,d}$.

For universally positive $f$, each set in \eqref{eq:spectrum}
contains $r_\gamma^d$. If $d_f\nmid d$, at least one set contains
an additional root. Both $P_{f,d}$ and $Q_{f,d}$ then have degree
strictly larger than $|\mathcal S_f|$.
\end{proof}

More generally, a step gives minimum order for $P_{f,d}$ precisely
when the $d$th powers within each Fourier support coincide. Their
common value is then $1$ or $-1$ by conjugation. In particular,
doubling any such step gives a multiple of $d_f$.

\begin{example}\label{ex:sign}
Number the vertices of $\aff A_3\otimes A_1$ cyclically, with
$1,3$ even, and take $f=x_1-x_3$. For positive initial data let
$X_j$ be the geometric mean of the two values at time $j$.
Both exchanges have numerator $1+X_j^2$, so the $X_j$ satisfy
the Kronecker recurrence of the introduction. Each update
interchanges the two values after division by their geometric
mean. Thus
\[ a_f(n)=(-1)^n\frac{x_1-x_3}{X_0}\,X_{2n}. \]
Write $H=(1+X_0^2+X_1^2)/(X_0X_1)>2$ and choose $z>1$ with
$z+z^{-1}=H$. The linear recurrence gives $X_j=c_+z^j+c_-z^{-j}$,
with both coefficients nonzero since
$X_{j-1}X_{j+1}-X_j^2=1$. It follows that
\[ P_{f,d}(X)=(X-(-z^2)^d)(X-(-z^2)^{-d}). \]
Indeed, the coefficients lie in $K$ since $z^2+z^{-2}=H^2-2\in K$,
and both ratios occur whenever $x_1\ne x_3$. The order is two at
every step, yet the roots are negative at odd steps. Thus $d_f=2$.
\end{example}

\begin{corollary}\label{cor:spacing}
Let $m_1=\deg P_{v,1}$ and let $g_v$ be the greatest common divisor
of the exponents occurring in $P_{v,1}$. Then $g_v\mid d_v$.
The polynomial $P_{v,d}$ gives a recurrence of shortest span
if and only if $d\mid g_v$. Thus the shortest span and the least
order occur at a common step if and only if $g_v=d_v$.

Among normalized recurrences the shortest span is $2m_1$ if
$P_{v,1}(0)=(-1)^{m_1/d}$ for some $d\mid g_v$, and $2(m_1+1)$
otherwise.
\end{corollary}

\begin{proof}
By \eqref{eq:span} the span is at least $2m_1$, with equality
exactly when $P_{v,1}(X)=P_{v,d}(X^d)$. This identity implies
$d\mid g_v$. Conversely, if $d\mid g_v$, writing $P_{v,1}$ as a
polynomial in $X^d$ gives a recurrence at step $d$ attaining the
bound.

The roots of $P_{v,1}$ are stable under multiplication by
$\mu_{g_v}$. Since $1\in\mathcal A_{v,\gamma}$ and ratios from
distinct degrees are never roots of unity, \eqref{eq:spectrum}
gives $\mu_{g_v}\subseteq\mathcal A_{v,\gamma}$ for every $\gamma$.
Hence $g_v\mid d_v$. Theorem~\ref{thm:spectrum} now gives the
assertion about a common step.

If $d\mid g_v$, then $P_{v,d}$ has degree $m_1/d$ and
constant term $P_{v,1}(0)$. This gives the stated sign test.
If every such step fails the test, $Q_{v,1}$ attains the next
possible span by Theorem~\ref{thm:integrability}.
\end{proof}

\begin{corollary}\label{cor:numerical}
Let $f$ be universally positive and $d_f\mid d$. At every positive initial point and for every
$j\in\Z$, the sequence $(a_f(j+dn))_{n\in\Z}$ is a positive linear
combination of geometric sequences with positive ratios. Its least
order in the shift of $n$ is the number of distinct roots of the
specialized $P_{f,d}$.
\end{corollary}

\begin{proof}
Each periodic sequence $r_\gamma^{-n}\sigma^n f_\gamma$ has period
dividing $d$. Thus
\[ a_f(j+dn)=\sum_{\gamma\in \mathcal S_f} (\sigma^j f_\gamma)(r_\gamma^d)^n. \]
Every coefficient is positive at the lift by Theorem~\ref{thm:positive}.
Equal ratios combine without cancellation. Vandermonde independence
gives the order.
\end{proof}

\subsection{Reciprocity}

\begin{proof}[Proof of reciprocity in Theorem~\ref{thm:spectrum}]
The same Weyl group element that relates incoming and outgoing
speeds also inverts the recurrence roots. To see this, let
$\kappa=0$ if $\eta$ preserves the two colors and $\kappa=1$ if
it interchanges them. Since $\eta$ preserves $A,B$, the map
$\Theta(x)_v=T_{\eta(v)}(\epsilon_v+\kappa)$ commutes with $F$
and satisfies $\Theta^2=F^\kappa$. It is birational and sends
the sequence at $v$ to a translate of the sequence at $\eta(v)$.
Consequently $\Theta^*P_{v,d}=P_{\eta(v),d}$ by minimality.

For $x=\pi(y)$ with $y\in\Omega$ we have
\[ \lim_{n\to\infty}\frac1n\log F^{qn}(x)=\iota h(y) \]
by \eqref{eq:estimate}. Replacing $y$ by $D^j y$ leaves this
limit unchanged since $D$ fixes $\lambda$. Thus the lift
$y'\in\Omega$ of $\Theta(x)$ satisfies $h(y')=\eta h(y)$.
Indeed, each coordinate is relabeled and shifted by at most one
iterate, and corresponding vertices have equal null root entries.

Choose $g\in G$ with $M_g^\tr=w_0=-\eta$ by
Theorem~\ref{thm:weyl} and the proof of Theorem~\ref{thm:scattering}.
Let $z_v=g(y_v)(y')$. By \eqref{eq:action} and
Theorem~\ref{thm:positive}, $z$ is positive and
$h(z)=w_0h(y')=-h(y)$. Thus $\lambda^\nu(z)>1$ for all
$\nu\in\mathcal N$. Theorem~\ref{thm:param} shows that $\pi$
is regular at $z$, so $\pi(z)=\pi(y')=\Theta(x)$ since $g$ fixes $K$.
Evaluate the factorization \eqref{eq:spectrum} for $P_{v,d}$
at $y$ and $z$. With positive
choices of radicals, each root $r_\gamma(y)^d\zeta^d$ becomes
$r_\gamma(y)^{-d}\zeta^d$, the reciprocal of its complex conjugate.
Since $P_{v,d}(x)$ has real coefficients, this gives the reciprocal
root multiset at $\Theta(x)$. This proves the identity since positive points are Zariski dense. The constant terms are reciprocal signs, hence equal,
so the same adjustment by $X+1$ applies to both polynomials.
For $m=\deg Q_{v,d}$ we obtain
$X^m Q_{v,d}(X^{-1})=(-1)^m Q_{\eta(v),d}(X)$, as claimed.
\end{proof}

\subsection{Reading the support from an exchange}
For finite sets of degrees we use the Minkowski sum
$\mathcal S+\mathcal S'=\{\alpha+\beta:\alpha\in\mathcal S,\ \beta\in\mathcal S'\}$.
For $k\ge0$ we write $k\mathcal S$ for the sum of $k$ copies
of $\mathcal S$, with $0\mathcal S=\{0\}$.

\begin{lemma}\label{lem:sets}
For each vertex $v$ we have
\[ \mathcal S_v\subseteq (\gamma_v+C^\tr\Z^r)\cap\conv\{w^\tr\gamma_v:w\in\cW\}. \]
The entire orbit of $\gamma_v$ occurs. Furthermore,
\begin{equation}\label{eq:sets}
 \mathcal S_v+\mathcal S_v=
 \left(\sum_{u\in V} A_{vu}\mathcal S_u\right)
 \cup\left(\sum_{u\in V} B_{vu}\mathcal S_u\right).
\end{equation}
\end{lemma}

\begin{proof}
The first assertions follow from \eqref{eq:pi}, \eqref{eq:action}
and Corollary~\ref{cor:polytope}. Every time translate of $\pi_v$
has the same degree support since $D^*$ preserves degrees.
Fix $y\in\Omega$ and apply \eqref{eq:system} at $\pi(t\cdot y)$.
Each variable is a Laurent polynomial in $t$ with strictly positive
coefficients by Theorem~\ref{thm:positive}. Thus products give
Minkowski sums of supports and addition gives their union.
\end{proof}

\subsection{Products of $\aff D_4$ with a path}
We will use the following observation here and in
Section~\ref{sec:examples}. If $\mu$ is a character with primitive
exponent vector, then $X^k-\mu$ is irreducible over $E$ for every
$k\ge1$. Indeed, extend that vector to a lattice basis and apply
Eisenstein's criterion in the coordinate $\mu$. Thus if $U^k-\mu$
annihilates the nonzero sequence $(\sigma^n \pi_{v,\gamma})_n$,
its minimal polynomial over $E$ is $X^k-\mu$. To find $P_{v,1}$
we multiply the minimal polynomials of the individual summands,
since their root sets are disjoint by Proposition~\ref{prop:allsteps}.

For $s\ge3$ consider $\aff D_4\otimes A_{s-1}$. Number the stars
along the path starting at one and let $v$ be the center of the
first star. Write $e_1,\ldots,e_{s-1}$ for the standard basis of
$\Z^{s-1}$ and set $e_0=e_s=0$. We use the characters
\[ \alpha_j=e_j-e_{j-1},\qquad u_j=\lambda^{\alpha_j}\quad(1\le j\le s),\qquad \prod_{j=1}^s u_j=1. \]
We take $q=2$ and use the multipliers of \eqref{eq:characters}.

\begin{proposition}\label{prop:d4}
The minimal polynomial at $v$ for step one is
\[ P_{v,1}(X)=\prod_{j=1}^s(X-u_j)\prod_{1\le j<k\le s}(X^2-u_ju_k). \]
Its degree is $s^2$. The least order is $s(s+1)/2$, first attained
at step two.
\end{proposition}

\begin{proof}
On each star the null root has coefficient two at the center and
one at each leaf, so $c_i=4$. Write $Y$ for the coordinate of the
center on slice $i$ and $L$ for the product of the four leaf
coordinates. Then $\lambda_i=L/Y^2$ for an even center and
$\lambda_i=Y^2/L$ for an odd center. The red updates give
$\sigma Y=\lambda_i Y$ in either case. The characters $\lambda_i$
are primitive and have disjoint supports.

The dual simple reflections for $A_{s-1}$ interchange consecutive
$\alpha_j$. Thus the orbits for a leaf and the center of the first star
are $\{\alpha_j\}$ and $\{2\alpha_j\}$, respectively.
The differences $\alpha_j-\alpha_{j+1}=C^\tr e_j$, $1\le j<s$,
form a basis of $C^\tr\Z^{s-1}$. So do the differences
$\alpha_j-\alpha_1$ for $2\le j\le s$. By Lemma~\ref{lem:sets}
each degree at the center is of the form
\[ 2\alpha_1+\sum_{j=2}^s n_j(\alpha_j-\alpha_1), \qquad n_j\in\Z_{\ge0},\qquad \sum_{j=2}^s n_j\le2. \]
Indeed, the lattice condition gives integrality and the convex hull
gives the inequalities. The possibilities are $2\alpha_j$ and
$\alpha_j+\alpha_k$ for $j<k$.

All $2\alpha_j$ occur. In the red product at the center, three
leaves can contribute $\alpha_1$ and the fourth $\alpha_2$.
Their sum $3\alpha_1+\alpha_2=2e_1+e_2$ has an odd coordinate,
so it cannot be a sum of two degrees of the form $2\alpha_j$.
By \eqref{eq:sets} some $\alpha_j+\alpha_k$ occurs, and symmetry
gives all the others.

In one step the leading summand at the center is multiplied by
$u_1$. Since the Galois action commutes with $\sigma$, its
conjugates have multipliers $u_j$. The summand of degree
$\alpha_j+\alpha_k$ is multiplied by $u_ju_k$ after two steps.
Since $s\ge3$, the vector $\alpha_j+\alpha_k$ has a coordinate
equal to $1$ or $-1$. Thus $u_ju_k$ is primitive and $X^2-u_ju_k$
is irreducible over $E$. This proves the product formula. At step
two the roots are exactly $u_ju_k$ for $j\le k$, one for each
degree in the support. This gives the claimed minimum by
Theorem~\ref{thm:spectrum}.
\end{proof}

\begin{corollary}\label{cor:counter}
At the center of the first star of $\aff D_4\otimes A_{s-1}$,
$s\ge3$, the unique normalized recurrence of shortest span has
step one. Its order is $s^2$ if $s\equiv0,1\bmod 4$ and $s^2+1$
otherwise. At every positive initial point we have $J_3<0$,
and the polynomial has a negative real root.
\end{corollary}

\begin{proof}
Write $E_j$ for the $j$th elementary symmetric function of
$u_1,\ldots,u_s$. The product in Proposition~\ref{prop:d4} has
constant term $(-1)^{s+\binom s2}$ since $\prod_j u_j=1$.
Thus normalization requires the extra factor $X+1$ precisely when
$\binom s2$ is odd. Before normalization, comparison of the three
highest powers below the leading term gives
\[ J_1=E_1,\qquad J_2=0,\qquad J_3=E_3-E_1E_2. \]
Indeed, the product of the quadratic factors begins with
$X^{s(s-1)}-E_2X^{s(s-1)-2}$. Multiplying by $X+1$ leaves $J_3$
unchanged because $J_2=0$. By Theorem~\ref{thm:positive} the $u_j$
are positive at the lift of any positive point. Each quadratic
factor has a negative root, and
\[ -J_3=2E_3+\sum_{j\ne k}u_j^2u_k>0. \]

At every step $d\ge2$ the order is at least $s(s+1)/2$ by
Proposition~\ref{prop:d4}. The time span is therefore at least
$2s(s+1)>2(s^2+1)$. Thus $Q_{v,1}$ gives the unique normalized
recurrence of shortest span by Theorem~\ref{thm:integrability}.
\end{proof}

In fact, at step one every recurrence whose coefficients are
regular at a positive point has some $J_k<0$ there. Division by
the monic $P_{v,1}$ shows that the negative root persists upon
specialization, whereas nonnegative $J_k$ would give
$(-1)^m P(-x)=\sum_k J_k x^{m-k}>0$ for $x>0$.

\section{Weyl orbit sums and Laurent positivity}\label{sec:theta}

We first identify an integral basis for the algebra containing
the recurrence coefficients. For elements of this algebra,
nonnegativity in the initial cluster implies universal positivity.
We prove this by following the exponents under mutation.

\subsection{Periodic tropical solutions}
Call a weight $\omega\in\R^V$ \emph{periodic} if $\tau^j\omega=\omega$
for some $j>0$. These weights form the set $\Pi(\ker R)$. Indeed,
$\tau^q\Pi u=\Pi(u+Ru)$, so $\Pi(\ker R)$ consists of periodic
weights. Conversely, write $\omega=\Pi u$ by Lemma~\ref{lem:lift}.
If $\omega$ is periodic, \eqref{eq:line} gives
$\Pi(Ru)=\lim_{n\to\infty}\tau^{qn}\omega/n=0$.
Since $Ru\in\iota\R^r$, Theorem~\ref{thm:weyl} gives $Ru=0$.

Let $\mathcal H$ be the subalgebra of $\cU$ consisting of zero
and the functions $f$ with $\wt_\omega f\le0$ at every periodic
weight $\omega$.
To describe $\mathcal H$ on the cover, recall that
$R=\iota\Lambda^\tr$ and $\Lambda=\Xi\diag(2q/c_i)$, where
$\Xi=-\Sigma\iota^\vee$. The columns of $\Xi$ are primitive
with disjoint supports, so the saturation of $\Lambda\Z^r$ is
\[ M=\Xi\Z^r=(\ker R)^\perp\cap\Z^V. \]
Write $\Z[M]$ for the Laurent polynomials in $y$ with integer
coefficients and exponents in $M$.

\begin{proposition}\label{prop:periodic}
Pullback identifies $\mathcal H$ with $\pi^*\cU\cap\Z[M]$.
Every nonzero $f\in\mathcal H$ is conserved, has weight zero
at every periodic weight, and satisfies $\pi^*f=(\init_w f)(y)$
for $w\in\iota\cC^\circ$. For every nonzero $f\in\cU$ and every
$d\ge1$, the coefficients of $P_{f,d}$ and $Q_{f,d}$ belong
to $\mathcal H$.
\end{proposition}

\begin{proof}
Suppose $0\ne f\in\mathcal H$. By \eqref{eq:weight},
$\wt_u(\pi^*f)\le0$ for every $u\in\ker R$. In particular,
since $R\iota=0$, Proposition~\ref{prop:upper} gives
\[ \max_{\gamma\in\mathcal S_f}\langle\gamma,h\rangle=\wt_{\iota h}(\pi^*f)\le0\qquad(h\in\R^r). \]
Thus $\mathcal S_f=\{0\}$. By \eqref{eq:initial},
$\pi^*f=(\init_w f)(y)$ for every $w\in\iota\cC^\circ$.
In particular $\pi^*f$ is a Laurent polynomial over $\Z$.
Each exponent pairs nonpositively with both $u$ and $-u$ for
every $u\in\ker R$, so it lies in $M$.

Conversely, if $0\ne\pi^*f\in\Z[M]$, all its terms have weight
zero on $\ker R$. Thus $\wt_\omega f=0$ at every periodic weight
by \eqref{eq:weight}. The map $D$ fixes every character with
exponent in $M$ since it fixes a positive power of that character
and acts by monomials with coefficient one. Hence $F^*f=f$.

Finally, let $0\ne f\in\cU$. Take $\omega=\Pi u$ with $u\in\ker R$
and give $y_v^{1/q}$ weight $u_v/q$. Every root in
\eqref{eq:spectrum} has weight zero since $\Lambda^\tr u=0$.
Thus every nonzero elementary symmetric function of the roots
has weight at most zero. By \eqref{eq:weight} and
Theorem~\ref{thm:integrability} the coefficients of $P_{f,d}$
belong to $\mathcal H$, and so do those of $Q_{f,d}$.
\end{proof}

\subsection{The algebra of Weyl orbit sums}
For $p\in M$ write $p=\Lambda\gamma$ with $\gamma\in\Q^r$.
Then $g(y^p)=y^{\Lambda M_g\gamma}$ for $g\in G$. Indeed, after
raising both sides to a common denominator this is \eqref{eq:action}.
As in \eqref{eq:root-ratio}, unique factorization gives integral
exponents, and positivity of $g(y_v)$ on $\Omega$ fixes the sign
by Theorem~\ref{thm:positive}.

Write $Gp$ for the orbit of $p$ under this action. Each orbit in
$M$ contains a unique \emph{dominant} representative $\Xi a$ with
$a\in\Z_{\ge0}^r$. Indeed, by Theorem~\ref{thm:weyl} the matrices $M_g$
act on $\gamma$ through the dual Weyl group. The invariant
inner product with matrix $\mathsf W C$ identifies $\cC$ with the
nonnegative orthant in the dual space. The positive diagonal factor
in $\Lambda$ preserves this orthant.

For each dominant $p\in M$ let $O_p\in K$ be defined by
\[ \pi^*O_p=\sum_{p'\in Gp}y^{p'}. \]
This \emph{orbit sum} descends to $K$ since $E^G=K$. We count
each distinct exponent once.

\begin{proposition}\label{prop:invring}
Pullback identifies $\mathcal H$ with $\Z[M]^G$. The $O_p$
form a $\Z$-basis of $\mathcal H$, and $H_i=O_{\Xi e_i}$ for
$1\le i\le r$ freely generate it as a polynomial algebra over $\Z$.
\end{proposition}

\begin{proof}
Both $\lambda^{\gamma_v}$ and its inverse are integral over each
cluster Laurent ring by \eqref{eq:roots} and Theorem~\ref{thm:integrability}.
The $\gamma_v$ generate $\Z^r$, so the same holds for every
$\lambda^\gamma$. Each $y^p$ with $p\in M$ has a positive power
of this form. Thus $O_p$ is integral over every cluster Laurent
ring. Normality gives $O_p\in\cU$. By Proposition~\ref{prop:periodic}
we obtain $\pi^*\mathcal H=\Z[M]^G$, with the orbit sums as a basis.

For generation we use the triangular argument for Weyl invariants
\cite[Chapter~VI, \S3]{Bourbaki}. Fix $h\in\cC^\circ\cap\Q^r$ and
give $p=\Lambda\gamma\in M$ the weight $\langle\gamma,h\rangle$.
Each orbit has a unique maximum at its dominant representative.
Indeed, if $\gamma_i<0$, applying $s_i^\tr$ strictly increases
the pairing since $(Ch)_i>0$. Thus $\prod_i H_i^{a_i}$ pulls
back to a sum with unique leading monomial $y^{\Xi a}$ of
coefficient one. These monomials are distinct, proving algebraic
independence. Subtracting $O_{\Xi a}$ leaves only orbit sums of
strictly smaller maximum weight. The maximum weights are
nonnegative with bounded denominators, so induction proves
generation.
\end{proof}
\begin{theorem}\label{thm:orbit}
For $0\ne f\in\mathcal H$ the following conditions are equivalent.
\begin{enumerate}
\item The function $f$ is universally positive.
\item Its Laurent coefficients in the initial cluster are nonnegative.
\item The Laurent coefficients of $\pi^*f$ are nonnegative.
\item The coefficients of $f$ in the basis of orbit sums are nonnegative.
\end{enumerate}
In particular, every $O_p$ is universally positive.
\end{theorem}

Clearly (1) implies (2). Taking an initial form gives (3),
which is equivalent to (4) by Proposition~\ref{prop:invring}.
We will deduce (1) from (3) by following the exponents under
mutation. Conservation gives a bound in both time directions.

\subsection{Coefficients in a scattering diagram}
We use the \emph{cluster scattering diagram} with the column
convention of \cite[Example~4.2]{CMMM}. Let $\mathsf B$ denote
the current exchange matrix, either $\mathsf P$ or $-\mathsf P$.
Then $\mathsf B\mathsf H$ is skew-symmetric. Fix
$h\in\cC^\circ\cap\Z^r$ and take $\ell=\Sigma\iota h$ for
$\mathsf B=\mathsf P$ and $\ell=-\Sigma\iota h$ otherwise. Thus
\begin{equation}\label{eq:height}
 \mathsf B^\tr\ell=(A-B)\iota h=\iota Ch>0.
\end{equation}
We use $\langle\ell,m\rangle$ as the \emph{height} of $x^m$
in this section.

The walls are cones of codimension one in the real exponent space.
We use consistency and positivity
\cite[Theorems~1.12 and~1.13]{GHKK} in the following form.
Each wall lies in $n^\perp$ for an integral normal $n$ positively
proportional to $\mathsf H^{-1}k$ with $0\ne k\in\Z_{\ge0}^V$.
Its function $W$ is a series in $x^{\mathsf B k}$
with constant term one and nonnegative integer coefficients
\cite[Lemma~4.3 and Theorem~4.11]{CMMM}. Crossing from
$\langle n,z\rangle>0$ to $\langle n,z\rangle<0$ acts by
\[ x^u\longmapsto x^u W^{\langle n,u\rangle}. \]
The reverse crossing uses the opposite power. The initial
wall normal to $e_i$ has function $1+x^{\mathsf B e_i}$.

For a Laurent polynomial $f$ in the given cluster, let $f_z$
denote the series obtained by crossing walls from the positive
orthant to a generic point $z$. Consistency means that the
result is independent of the path. Every exponent lies
in $\operatorname{supp}f+\mathsf B\Z_{\ge0}^V$, and every
nonconstant contribution from a wall strictly increases height.
Thus by \eqref{eq:height} we need only finitely many degrees
$k$, and hence finitely many walls, to compute any coefficient.
In particular we may use principal coefficients, recording each
increment $\mathsf B k$ by an extra factor $Y^k$, and then
set $Y=1$ even if $\mathsf B$ is singular.

In a \emph{cluster chamber}, the series $f_z$ for $f\in\cU$
is its Laurent expansion in the corresponding cluster up to
an invertible integral monomial change of variables
\cite[Theorem~4.4]{GHKK}. Indeed, across adjacent chambers
the wall map and the monomial change together give the exchange
relation. This rational identity specializes from principal
coefficients at each exchange. Since $f$ is Laurent in both
clusters, expanding the rational expression gives the same
Laurent polynomial after cancellation. We use the height in the
original diagram throughout, even for a distant cluster.

Following the coefficient argument in \cite[proof of
Proposition~6.4(3)]{GHKK} and \cite[proof of Theorem~1]{Mandel},
we define for each $m\in\Z^V$
\[ \alpha_m(f)=[x^m]f_z\qquad\text{for generic $z$ sufficiently close to $m$}. \]
Among the finitely many relevant walls only those through $m$
can separate such points. If $\langle n,m\rangle=0$, every
possible contribution to $x^m$ comes from an exponent with
the same pairing with $n$, since $\langle n,\mathsf B k\rangle=0$.
The crossing fixes these terms, so $\alpha_m(f)$ is well defined.

There is a useful case in which we can read this coefficient
directly in the given cluster. If $m=-\mathsf B\mathsf H w$ and
$\wt_w f\le0$, then
\begin{equation}\label{eq:top}
 \alpha_m(f)=[x^m]f.
\end{equation}
Indeed, on a segment from the positive chamber to a point
sufficiently close to $m$, every relevant wall crossed has
$\langle n,m\rangle\le0$. Each nonconstant term of its function
changes the weight by a positive multiple of
$\langle\mathsf B k,w\rangle=\langle\mathsf H^{-1}k,m\rangle$.
Thus the weight never increases. When the change is strict
no new term of weight zero can appear, and in case of equality
the coefficient of $x^m$ is unchanged. This proves \eqref{eq:top}
since $\langle m,w\rangle=0$.

\begin{lemma}\label{lem:recover}
If $\alpha_m(f)\ge0$ for every $m$, all coefficients of every $f_z$
are nonnegative. The numbers $\alpha_m(f)$ determine $f$.
\end{lemma}

\begin{proof}
Proceed by increasing height, starting at the minimum height in
$f$. Follow a generic segment from a point sufficiently close
to $m$ to $z$. At a wall separating $m$ from $z$, the power
used in the crossing for any term contributing to $x^m$ is
$|\langle n,m\rangle|$. Thus the coefficient of $x^m$ changes
by a nonnegative combination of coefficients of lower height.
Walls through $m$ do not change it. Starting from $\alpha_m(f)$
proves the first assertion. Applying it to $f$ and $-f$ when
all $\alpha_m(f)$ vanish proves uniqueness.
\end{proof}

\subsection{Mutation and tropical evolution}
We next compare $\alpha_m(f)$ before and after mutating one color.
For a single mutation at $i$ and a sign $s=\pm1$, let
$L_s$ fix the coordinate vectors other than $e_i$ and send
$e_i$ to $-e_i+[s\mathsf B e_i]_+$, with positive part taken
coordinatewise. The \emph{tropical mutation of exponents} sends
$m$ to $L_s m$ on the half-space $s m_i\ge0$. For a whole
color $I$ these maps commute, and we denote their product by
$T_I$. Write $\tau_I$ for the corresponding tropical update
of weights.

\begin{lemma}\label{lem:transport}
Suppose that $f\in\cU$ and write $\alpha'_m$ for the coefficients
computed in the seed after mutation at $I$. Then
\[ \alpha'_{T_I m}(f)=\alpha_m(f),\qquad T_I(-\mathsf B\mathsf H w)=-\mathsf B'\mathsf H\,\tau_I w, \]
where $\mathsf B'=-\mathsf B$ is the new exchange matrix.
\end{lemma}

\begin{proof}
We use mutation invariance of scattering diagrams
\cite[Definition~1.22 and Theorem~1.24]{GHKK}. In seed
coordinates, on either open half-space the linear map $L_s$
identifies the walls and conjugates their crossing maps by
$x^u\mapsto (x')^{L_s u}$. The wall $m_i=0$ itself is replaced
under mutation. We can compare the two coefficients without
crossing any of the hyperplanes $m_i=0$ for $i\in I$.

Indeed, let $J=\{i\in I:m_i<0\}$ and start in the cluster
chamber obtained by mutating $J$. In the new diagram this same
cluster is obtained by mutating $I\setminus J$. In the old
coordinates the chamber has negative $i$th coordinate for
$i\in J$ and positive $i$th coordinate for $i\in I\setminus J$.
Join an interior point to a generic point near $m$ with these
same signs. Along the segment $T_I$ is a single linear map.
It identifies the two Laurent expressions at the start by the
cluster chart comparison above, and conjugates each subsequent
crossing. This proves the first equality.

To apply the cited mutation theorem even for singular $\mathsf B$,
start with the principal extension, whose upper and lower
submatrices are $\mathsf B$ and the identity. Mutating $I$
negates the columns of the lower submatrix indexed by $I$
and adds integral combinations of them to its other columns.
It stays unimodular, so a change of frozen basis gives the
principal extension for $\mathsf B'$. The linear changes of
mutable exponents are independent of the frozen exponents.
By \eqref{eq:height} we may set the frozen variables to one
in the two diagrams being compared. No such specialization
in a partially mutated diagram is needed.

For the second equality consider one mutation, with current
matrix $\mathsf B$ and new matrix $\mathsf B_i$. If
$m=-\mathsf B\mathsf H w$, then
$m_i=\mathsf H_{ii}\langle\mathsf B e_i,w\rangle$ by skew-symmetry.
Thus $s$ selects a monomial of maximal exchange weight, and
the new weight is $L_s^\tr w$. Matrix mutation gives
$\mathsf B_i\mathsf H=L_s\mathsf B\mathsf H L_s^\tr$.
Since $L_s^2=1$, we obtain
$L_s m=-\mathsf B_i\mathsf H L_s^\tr w$. Iteration gives the result.
\end{proof}

\subsection{The dominant exponents}
We return to the initial cluster. We show that for $f\in\mathcal H$
all the information in the coefficients $\alpha_m(f)$ is already
present in the initial form at $\iota h$.

\begin{proposition}\label{prop:coeff}
For $f\in\mathcal H$ we have
\[ \alpha_m(f)=\begin{cases}
 [y^m]\pi^*f & \text{if }m\in\Xi\Z_{\ge0}^r,\\
 0 & \text{otherwise}.
 \end{cases} \]
\end{proposition}

\begin{proof}
Suppose $\alpha_m(f)\ne0$. We first write $m=-\mathsf P\mathsf H w$.
Indeed, every weight in $\ker\mathsf P^\tr=\ker(A-B)$ is
periodic. This kernel is preserved by each red color update
since $A$ and $B$ commute and both interchange the color spaces.
On it the red and blue updates coincide, and the blue evolution
has finite order since it preserves the positive definite
integral form $\mathsf H(2I-B)$. Applying
Proposition~\ref{prop:periodic} to both signs of each weight
in the kernel gives $\operatorname{supp}f\subseteq\operatorname{im}\mathsf P$.
The same holds for $m$, since walls add vectors in this image.

By conservation the Laurent expression of $f$ is the same
in every time translate of the initial cluster. Applying
Lemma~\ref{lem:transport} in both directions, we obtain
\[ -\mathsf P\mathsf H\,\tau^j w\in\operatorname{supp}f+\mathsf P\Z_{\ge0}^V\qquad(j\in\Z). \]
By \eqref{eq:height} the heights of these exponents are bounded
below. Equivalently, $\langle\mathsf H\iota Ch,\tau^j w\rangle$
is bounded above.

Let $u_t$ be the tropical solution starting at $w$ and write
$b_t=\langle\mathsf H\iota Ch,u_t\rangle$. The vector
$\mathsf H\iota Ch$ is strictly positive and is a left
$2$-eigenvector of $A$. Hence
\[ b_{t+1}-2b_t+b_{t-1}=\langle\mathsf H\iota Ch,[(B-A)u_t]_+\rangle\ge0. \]
The sums $b_{2j}+b_{2j+1}$ are bounded above for all $j\in\Z$.
A nonconstant convex sequence on $\Z$ grows at least linearly
in one direction, so $b_t$ is constant. Thus the red term always
attains the maximum. In particular $\tau^{qj} w=w+jRw$ and
$(A-B)(w+jRw)\ge0$ for every $j\in\Z$. This forces
$(A-B)Rw=0$. Since $Rw\in\iota\R^r$ and $(A-B)\iota=\iota C$,
we have $Rw=0$.

Thus $w$ is periodic and $\wt_w f=0$, so \eqref{eq:top}
gives $\alpha_m(f)=[x^m]f$. Moreover $Rw=0$ means that $w$ is
orthogonal to $M$. Since $-\mathsf P\mathsf H\iota=\Xi\diag(\kappa_i)C$,
skew-symmetry gives $\iota^\tr m=0$. Thus $x^m$ occurs in
the initial form at $\iota h$, which is $\pi^*f$ by
Proposition~\ref{prop:periodic}.
In particular $m=\Xi a$ for some integral $a$. The identity
$-\Sigma m=\mathsf H(A-B)w\ge0$ gives $a\ge0$.

Conversely, if $m=\Xi a$ with $a\ge0$, we may take
$w=\iota C^{-1}\diag(\kappa_i)^{-1}a$. This weight is fixed by
$\tau$ and satisfies $m=-\mathsf P\mathsf H w$. As $\iota^\tr m=0$,
\eqref{eq:top} gives $\alpha_m(f)=[x^m]f=[y^m]\pi^*f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
Suppose $\pi^*f$ has nonnegative Laurent coefficients. By
Proposition~\ref{prop:coeff} all $\alpha_m(f)$ are nonnegative.
Lemma~\ref{lem:recover} applied in the cluster chambers gives
universal positivity.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Toeplitz minors}

\begin{proof}[Proof of Theorem~\ref{thm:laurent}]
By Proposition~\ref{prop:periodic} the recurrence coefficients
belong to $\mathcal H$, which equals $\Z[H_1,\ldots,H_r]$ by
Proposition~\ref{prop:invring}.

Suppose $d_f\mid d$. Each $\rho_\gamma=y^{d\Lambda\gamma/q}$
has exponent in $M$ by \eqref{eq:root-ratio}. Writing $U$ for
the matrix of the shift, with $U_{i,i+1}=1$, we have
\[ \sum_{k=0}^m\pi^*J_k Z^k=\prod_{\gamma\in\mathcal S_f}(1+\rho_\gamma Z),\qquad \pi^*\mathcal J=\prod_{\gamma\in\mathcal S_f}(I+\rho_\gamma U). \]
Only the order-preserving matching can contribute to a minor
of one factor. It gives a power of $\rho_\gamma$ if each index
stays fixed or increases by one, and zero otherwise. By
Cauchy--Binet the minor of the product is a finite sum of
characters with exponents in $M$, one per sequence of such moves.

A sequence exists precisely when $0\le j_a-i_a\le m$ for all $a$.
Necessity is clear. For sufficiency take the strictly increasing
lists $\bigl(\min(i_a+k,j_a)\bigr)_{a=1}^s$ for $0\le k\le m$.
By Theorem~\ref{thm:orbit} every nonzero minor is universally
positive, including the individual coefficients.

Conversely, suppose a recurrence for $a_f$ at step $d$ has coefficients
regular at a positive point and its Toeplitz matrix is totally
nonnegative there. By the finite Aissen--Schoenberg--Whitney
theorem \cite{ASW}, the specialized polynomial $\sum_k J_k Z^k$
has only real nonpositive zeros. Its constant term is one, so
all nonzero roots of $X^m\sum_k J_k(-1/X)^k$ are positive.
This polynomial is divisible by the specialized $P_{f,d}$, since
division by a monic polynomial commutes with specialization here.
As $P_{f,d}(0)=\pm1$, Theorem~\ref{thm:spectrum} gives $d_f\mid d$.
\end{proof}

For the stars of Corollary~\ref{cor:counter} we have $2q/c_i=1$.
At step one the orbits of $u_1^2u_2$ and $u_1u_2u_3$ give
$-J_3=O_{\Xi(e_1+e_2)}+2O_{\Xi e_3}$, with $e_s=0$ as before.
Thus $-J_3$ is universally positive. At step two the roots
$u_ju_k$ with $j\le k$ give $J_1=O_{2\Xi e_1}+O_{\Xi e_2}$.

\subsection{Identification with theta functions}
We characterize \emph{cluster theta functions} by their coefficients.
For $p\in\Z^V$ write
\[ \vartheta_p^{\rm prin}=\sum_{k\in\Z_{\ge0}^V}a_k x^{p+\mathsf P k}Y^k. \]
For $m=p+\mathsf P k$ we require that near $m$ the coefficient
of $x^mY^k$ be one if $k=0$ and zero otherwise. This determines
$a_k$ recursively, since crossings add only contributions of
smaller total $Y$-degree to $a_k$. The resulting series is the
principal theta series by the coefficient formula of Cheung,
Magee, Mandel and Muller \cite[Lemmas~2.2, 2.3 and~4.3]{CMMM}.
When it is finite let $\vartheta_p$ denote its value at $Y=1$.

\begin{corollary}\label{cor:theta}
The series $\vartheta_p^{\rm prin}$ is finite with
$\vartheta_p\in\mathcal H$ if and only if $p=\Xi a$ for some
$a\in\Z_{\ge0}^r$. In that case $\vartheta_p=O_p$.
\end{corollary}

\begin{proof}
Keeping track of $Y$-degrees in Lemma~\ref{lem:recover}
gives $a_k\ge0$. By \eqref{eq:height} we can set $Y=1$ termwise
to obtain a formal series with $\alpha_m=\delta_{mp}$.
Lemma~\ref{lem:recover} gives uniqueness also for such series,
since there are only finitely many terms below any given height.

For dominant $p$, Proposition~\ref{prop:coeff} gives the same
coefficients for $O_p$. Thus the specialization equals $O_p$,
and nonnegativity implies finiteness of the principal series.
Conversely, if $\vartheta_p\in\mathcal H$, then
$\alpha_p(\vartheta_p)=1$ forces $p$ to be dominant.
\end{proof}

For one slice the orbit sum for $a>0$ is $u^a+u^{-a}$,
where $u=y^{\Xi e_1}$. This gives $H$ and $H^2-2$ in
Example~\ref{ex:kronecker}. For $B=0$ the imaginary label
of Reading and Stella is $-\mathsf P\delta_1^\vee/2=\Xi e_1$,
so we recover the coefficient-free form of their Chebyshev
recurrence \cite[Theorem~3.3]{RS}.

\section{Two examples of minimum order}\label{sec:examples}

\subsection{A pair with two affine types}
Let $\epsilon_1=\epsilon_4=0$ and $\epsilon_2=\epsilon_3=1$.
Consider the matrices
\[ A=\begin{pmatrix}0&2&0&0\\2&0&0&0\\0&0&0&1\\0&0&4&0\end{pmatrix}, \qquad B=\begin{pmatrix}0&0&2&0\\0&0&0&1\\1&0&0&0\\0&2&0&0\end{pmatrix}. \]
The slices have types $A_1^{(1)}$ and $A_2^{(2)}$, so this pair
cannot be a tensor product. Both blue components have type $B_2$.
The matrices commute and have common symmetrizer
$\mathsf H=\diag(2,2,4,1)$. On the first slice both null vectors
are $(1,1)^\tr$. On the second they are $\delta_2=(1,2)^\tr$
and $\delta_2^\vee=(2,1)^\tr$. Thus $c_1=1$, $c_2=2$. Each red
reflection acts by $-1$ modulo its null line, so their product on
each slice acts trivially there. Hence $q=1$ works, and we obtain
\[ \lambda_1=(y_2/y_1)^2,\qquad \lambda_2=y_3^2/y_4,\qquad C=\begin{pmatrix}2&-2\\-1&2\end{pmatrix}. \]

Let $e=e_2$ and $f=e_1-e_2$. The dual reflection $s_1^\tr$ fixes
$e$ and negates $f$, while $s_2^\tr$ interchanges $e$ and $f$.
Write $\mathcal E=\{\pm e,\pm f\}$ and $\mathcal F=\{\pm e\pm f\}$
with independent signs. We claim that
\begin{align*}
 \mathcal S_1=\mathcal S_2&=\mathcal F\cup\{0\},\qquad
 \mathcal S_3=\mathcal E,\\
 \mathcal S_4&=\{2u:u\in\mathcal E\}\cup\mathcal F\cup\{0\}.
\end{align*}
Indeed, $C^\tr\Z^2$ consists of the vectors whose coordinates in
the basis $e,f$ have even sum. With $\gamma_1=\gamma_2=e+f$,
$\gamma_3=e$ and $\gamma_4=2e$, the lattice and convex hull
conditions in Lemma~\ref{lem:sets} give the inclusions from
left to right.

For the reverse inclusions, the orbit of $e$ gives
$\mathcal S_3=\mathcal E$. At vertex one the blue product
contributes $e+f\in\mathcal E+\mathcal E$. Since this degree
is absent from $\mathcal F+\mathcal F$, \eqref{eq:sets} forces
$0\in\mathcal S_1$. The red product at vertex two now contributes
$0+(e+f)$, forcing $0\in\mathcal S_2$. At vertex four the red
product contributes $3e+f$. Its odd coordinates force
$\mathcal S_4$ to meet $\mathcal F$, hence to contain this orbit.

It remains to prove $0\in\mathcal S_4$. Fix $y\in\Omega$.
Write $Z,W$ for the third and fourth coordinates of $\pi(t\cdot y)$,
and let $Z_\gamma=[t^\gamma]Z$ and $W_\gamma=[t^\gamma]W$ denote
their coefficients. For a Laurent polynomial $P$ write
$P^\pm(t)=P(\lambda(y)^{\pm1}t)$. Since $q=1$ these substitutions
advance or reverse the sequences by one step. Keeping the red
products in the exchanges at vertices three and four gives the
coefficientwise inequalities $W\le Z^-Z$ and $Z^4\le WW^+$.

Suppose $W_0=0$. The only pair of degrees in $W$ with sum $2e$
is then $e+f,e-f$. In $Z^-Z$ the degree $e\pm f$ comes from
$e$ and $\pm f$ in either order. With $a=\lambda^e$ and
$b=\lambda^f$ we obtain
\begin{align*}
 12 Z_e^2 Z_f Z_{-f}
   &\le [t^{2e}]Z^4\le (ab+a/b) W_{e+f} W_{e-f}\\
   &\le (ab+a/b)(a^{-1}+b^{-1})(a^{-1}+b) Z_e^2 Z_f Z_{-f}.
\end{align*}
The factor $12$ counts the permutations of $e,e,f,-f$.
Cancel the strictly positive common product. For every
$\varepsilon>0$ the point $y^\varepsilon$ lies in $\Omega$.
Replacing $y$ by $y^\varepsilon$ and letting $\varepsilon\downarrow0$
would give $12\le8$, a contradiction. The four minimum orders are
therefore $5,5,4,9$ by \eqref{eq:roots} and Theorem~\ref{thm:spectrum}.

The factors $2q/c_i$ enter the orbit representatives. For example, at
vertex four the first coefficient at step one is
$J_1=1+O_{2\Xi e_1}+O_{2\Xi e_2}$. Indeed, the
two nonzero orbits have representatives $e_1,2e_2$, and
$\Lambda=\Xi\diag(2,1)$.

\Needspace{10\baselineskip}
\subsection{The affine diagram \texorpdfstring{$\aff E_6$}{E6}}
In $\aff E_6\otimes A_1$ the center is joined to three arms of
length two. Take the center and leaves at even times. Denote the
leaf and middle sequences on arm $i$ by $a_{i,n}$ and $b_{i,n}$,
respectively, and the central sequence by $c_n$. The exchanges are
\begin{align*}
 a_{i,n}a_{i,n+1}&=1+b_{i,n},\qquad
 c_nc_{n+1}=1+\prod_{j=1}^3 b_{j,n},\\
 b_{i,n-1}b_{i,n}&=1+a_{i,n}c_n .
\end{align*}
Pallister obtained linear relations for the leaves and middle
vertices \cite[Theorems~4.10 and~4.14]{Pal}. Liu proved minimality
at the leaves by specialization \cite[Remark~5.12]{Liu}. We give
a common proof for all vertices by determining the periods of
the homogeneous summands.

\begin{proposition}\label{prop:e6}
There is a common conserved quantity $H$ for which the monic minimal
polynomials in $U$ are
\[ \begin{aligned}
  \text{leaf}\qquad &X^{12}-HX^6+1,\\
  \text{middle vertex}\qquad &(X^3-1)(X^6-HX^3+1),\\
  \text{center}\qquad &(X^4-HX^2+1)(X^{12}-HX^6+1).
\end{aligned} \]
These are the minimal polynomials conjectured by Keller and
Scherotzke \cite[\S10]{KS} for $\aff E_6$.
\end{proposition}

\begin{proof}
Write $Y$, $\ell_i$, $m_i$ for the monomial coordinates on the
cover at the center, leaf $i$ and middle vertex $i$, respectively.
Let $M_0=\prod_i m_i$ and $L_0=\prod_i\ell_i$. The red update is
\[ Y'=M_0/Y,\qquad \ell_i'=m_i/\ell_i,\qquad m_i'=Y'/\ell_i. \]
We take $q=6$. The entries of $\delta_1$ are $1,2,3$ from a leaf
to the center. Thus $c_1=12$, and \eqref{eq:characters} gives the
primitive character $\lambda=M_0^2/(Y^3L_0)$. The red update and
\eqref{eq:lambda} give
\[ \sigma^2Y=\lambda Y,\qquad \sigma^3m_i=\lambda m_i,\qquad \sigma^6\ell_i=\lambda\ell_i. \]
The Weyl group inverts $\lambda$, so $H=\lambda+\lambda^{-1}$
belongs to $K$ and is conserved.

For $C=(2)$, Lemma~\ref{lem:sets} bounds the supports at a leaf,
a middle vertex and the center by $\{\pm1\}$, $\{\pm2,0\}$ and
$\{\pm3,\pm1\}$, respectively. Both extremes occur in each case.
At the center the red product contributes $2+2-2=2$. Since
$2\notin\{\pm3\}+\{\pm3\}$, the center exchange and reflection
force both $1$ and $-1$ there.

Wherever the degrees $\pm1$ occur they contribute the irreducible
factors $X^6-\lambda^{\pm1}$ by \eqref{eq:lambda}. At the center
$Y$ contributes $X^2-\lambda$ and its conjugate contributes
$X^2-\lambda^{-1}$ since $G$ commutes with $\sigma$. This proves
the leaf and center formulas. Likewise the extreme degrees at a
middle vertex give $X^6-HX^3+1$.

It remains to determine the period of the degree-zero term
$Z_{i,n}$ of $b_{i,n}$. Divide the variables $a_{i,n},b_{i,n},c_n$
by their leading monomials and denote the terms of degree $-2$
in the quotients by $\alpha_{i,n},z_{i,n},\chi_n$, respectively.
Then $Z_{i,n}=m_{i,n}z_{i,n}$ with $m_{i,n}=\sigma^n m_i$.
Writing $d_{i,n}=1/m_{i,n}$, we obtain from the exchanges
\begin{align*}
 \alpha_{i,n}+\alpha_{i,n+1}&=z_{i,n}+d_{i,n},\qquad
 \chi_n+\chi_{n+1}=\sum_j z_{j,n},\\
 z_{i,n-1}+z_{i,n}&=\alpha_{i,n}+\chi_n .
\end{align*}
Only at a leaf does the constant $1$ contribute at this degree.
Adding the last identity at $n$ and $n+1$ eliminates $\alpha$
and $\chi$. With $T=U+U^{-1}$ acting on the sequences in $n$,
we obtain
\[ (T+1)z_i=d_i+\sum_j z_j,\qquad (T-2)\sum_j z_j=\sum_j d_j, \]
where the second equality follows by summing the first.
Eliminating $\sum_j z_j$ gives
\[ (T+1)^2(T-2)z_i=(T+1)\Big((T-2)d_i+\sum_j d_j\Big). \]
The right side lies in the $\lambda^{-1}$-eigenspace of $U^3$
since $m_{i,n+3}=\lambda m_{i,n}$. On the space $U^6=\lambda^{-2}$
containing $z_i$ by \eqref{eq:lambda}, the operator
$(T+1)^2(T-2)=U^{-3}(U^3-1)^2$ is invertible. Hence
$U^3z_i=\lambda^{-1}z_i$, so $Z_i$ has period dividing three and
\begin{equation}\label{eq:middle}
 (H-2)z_i=(T+1)\Big((T-2)d_i+\sum_j d_j\Big).
\end{equation}

To prove exact period three, observe that the $Y$-exponent of
$m_{i,n}$ is $-n$ for $n=-1,0,1$ by the red update, hence for
all $n$ by the shift through three steps. Thus $m_{i,n}d_{j,n+k}$
has $Y$-exponent $k$. Since $(T+1)(T-2)=U^2+U^{-2}-U-U^{-1}$,
multiplying \eqref{eq:middle} by $m_{i,n}$ and taking the
constant term in $Y$ gives
\[ [Y^0]\big((H-2)Z_{i,n}\big)=\sum_j m_{i,n}/m_{j,n}. \]
For $n=0,1$ these expressions are $\sum_j m_i/m_j$ and
$\sum_j\ell_j/\ell_i$, respectively. They differ, so $Z_i$ is
nonconstant. Its average over three steps is positive on $\Omega$
by Theorem~\ref{thm:positive}. Thus $X-1$ divides its minimal
polynomial. Nonconstancy forces the other irreducible factor
$X^2+X+1$ of $X^3-1$ over $E$. This proves the middle formula.

In the orientation of Keller and Scherotzke each arm points
toward the center. Their frieze relations \cite[\S\S2, 7]{KS}
use $c_{n+1}$ at index $n$ with unchanged leaf and middle indices.
This amounts to the birational change
$c_0\mapsto(1+\prod_i b_{i,0})/c_0$. The leaf recurrence
\cite[Theorems~3.1 and~7.1]{KS} then identifies $H$ with their
$X_\delta$.
\end{proof}

At the center $g_v=2$, so steps one and two give the same
shortest span by Corollary~\ref{cor:spacing}. At step two we have
\[ P_{v,2}(Z)=(Z^2-HZ+1)(Z^6-HZ^3+1). \]
The second factor has nonreal roots. Yet all entries of
$(J_0,\ldots,J_8)=(1,H,1,H,H^2,H,1,H,1)$ are universally positive
by Theorem~\ref{thm:orbit} since $H=O_{\Xi e_1}$. The
Toeplitz minor $J_2^2-J_1J_3=1-H^2$ is negative at every positive
point, where $H=\lambda+\lambda^{-1}>2$ by Theorem~\ref{thm:positive}.
Thus positivity of individual coefficients does not characterize
minimum order.

Since $\mathcal A_{v,1}=\mu_6$, we first attain the minimum order
four at step six. The roots $\lambda^{\pm1},\lambda^{\pm3}$ give
\[ P_{v,6}(Z)=(Z^2-HZ+1)(Z^2-(H^3-3H)Z+1). \]

\Needspace{31\baselineskip}


\begin{thebibliography}{99}

\bibitem{ASW}
M.~Aissen, I.~J.~Schoenberg and A.~Whitney,
\emph{On the generating functions of totally positive sequences~I},
J. Analyse Math. \textbf{2} (1952), 93--103.

\bibitem{ARS}
I.~Assem, C.~Reutenauer and D.~Smith,
\emph{Friezes}, Adv. Math. \textbf{225} (2010), 3134--3165.

\bibitem{BFZ}
A.~Berenstein, S.~Fomin and A.~Zelevinsky,
\emph{Cluster algebras III: Upper bounds and double Bruhat cells},
Duke Math. J. \textbf{126} (2005), 1--52.
\arxiv{math/0305434v3}.

\bibitem{Bourbaki}
N.~Bourbaki, \emph{Lie Groups and Lie Algebras, Chapters 4--6},
Elements of Mathematics, Springer, Berlin, 2002.

\bibitem{Chabert}
J.-L.~Chabert, \emph{Anneaux de Fatou},
Publ. S\'em. Math. Inform. Rennes (1972), fasc.~4,
\href{https://www.numdam.org/item/PSMIR_1972___4_A8_0/}{exp.~no.~8}, 1--13.

\bibitem{CMMM}
M.-W.~Cheung, T.~Magee, T.~Mandel and G.~Muller,
\emph{Valuative independence and cluster theta reciprocity},
\arxiv{2505.09585v2}.

\bibitem{Chin}
A.~Chin, \emph{Classification of Zamolodchikov periodic cluster algebras},
\arxiv{2510.18031v3}.

\bibitem{FZ}
S.~Fomin and A.~Zelevinsky,
\emph{Cluster algebras I. Foundations},
J. Amer. Math. Soc. \textbf{15} (2002), 497--529.
\arxiv{math/0104151}.

\bibitem{GP}
P.~Galashin and P.~Pylyavskyy,
\emph{Quivers with subadditive labelings: classification and integrability},
Math. Z. \textbf{295} (2020), 945--992.
\arxiv{1606.04878v2}.

\bibitem{GHKK}
M.~Gross, P.~Hacking, S.~Keel and M.~Kontsevich,
\emph{Canonical bases for cluster algebras},
J. Amer. Math. Soc. \textbf{31} (2018), 497--608.
\arxiv{1411.1394v2}.

\bibitem{IIKKN}
R.~Inoue, O.~Iyama, B.~Keller, A.~Kuniba and T.~Nakanishi,
\emph{Periodicities of T-systems and Y-systems, dilogarithm identities,
and cluster algebras I: Type B\raisebox{-.3ex}{\scriptsize r}},
Publ. Res. Inst. Math. Sci. \textbf{49} (2013), 1--42.
\arxiv{1001.1880v4}.

\bibitem{Kac}
V.~G.~Kac, \emph{Infinite-Dimensional Lie Algebras}, 3rd ed.,
Cambridge University Press, Cambridge, 1990.

\bibitem{KS}
B.~Keller and S.~Scherotzke,
\emph{Linear recurrence relations for cluster variables of affine quivers},
Adv. Math. \textbf{228} (2011), 1842--1862.
\arxiv{1004.0613v2}.

\bibitem{Liu}
S.~Liu, \emph{Generalized frieze varieties and Gr\"obner bases},
Math. Z. \textbf{311} (2025), no.~1, Paper No.~18.
\arxiv{2306.16106v1}.

\bibitem{Mandel}
T.~Mandel, \emph{Theta bases are atomic},
Compos. Math. \textbf{153} (2017), 1217--1219.
\arxiv{1605.03202v2}.

\bibitem{Pal}
J.~Pallister,
\emph{Linear relations and integrability for cluster algebras from affine quivers},
Glasg. Math. J. \textbf{63} (2021), 584--621.
\arxiv{1909.10306v4}.

\bibitem{Py}
P.~Pylyavskyy,
\emph{Zamolodchikov integrability via rings of invariants},
J. Integrable Syst. \textbf{1} (2016), xyw010.
\arxiv{1506.05378}.

\bibitem{PyDim}
P.~Pylyavskyy, \emph{Cylindrical dimers and monomial immanants},
\arxiv{2611.29860v1}.

\bibitem{RS}
N.~Reading and S.~Stella, \emph{Theta functions in acyclic affine type},
\arxiv{2603.23429v1}.

\end{thebibliography}
\end{document}